\documentclass[11pt,letterpaper,leqno]{amsart}
\usepackage{amsmath,amssymb}
\usepackage[hmargin=1in,vmargin=0.83in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,xcolor}
\definecolor{ink}{RGB}{27,46,135}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,pdfstartview=FitH,pdfcreator={},pdfproducer={}]{hyperref}
\pdftrailerid{}
\newtheorem{corollary}{Corollary}\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\Div}{\operatorname{div}}
\newcommand{\TF}{\mathrm{tf}}
\newcommand{\R}{\mathbb R}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi: #1}}
\allowdisplaybreaks[1]
\makeatletter
\g@addto@macro\@settitle{%
  \nobreak\vskip 7pt
  {\centering\normalfont\small\itshape
   The Nonlinear Point-Particle Limit, Fifth-Order Orbital Accuracy\\
   and a Universal Bound on Tidal Susceptibility\par}}
\makeatother
\hypersetup{pdftitle={},pdfauthor={},pdfsubject={},pdfkeywords={},pdfcreator={},pdfproducer={}}
\begin{document}
\title[Shrinking collisionless bodies]{Shrinking Collisionless Bodies on Newtonian Orbits:\\ Confinement and Tidal Response}
\author{C. M. Hong}
\address{Orchestration AI, Inc.}
\date{2 January 2027. \href{https://doi.org/10.5281/zenodo.25907030}{DOI 10.5281/zenodo.25907030}}
\begin{abstract}
We replace point masses on a collision-free Newtonian orbit by smooth spherical Vlasov--Poisson clouds of radius $O(\epsilon)$. On every fixed collision-free interval, including radial infall, the clouds remain confined and their centres follow the point masses to order $O(\epsilon^5)$. For initially undeformed clouds we derive the leading tidal correction from the nonlinear dynamics. The scaled quadrupole converges weakly in time to the response of Murali and Tremaine. The ratio of collisionless to fluid susceptibility at fixed density lies strictly between $6/11$ and one. We determine the limiting oscillation energy and construct prepared clouds with uniform convergence. For undeformed clouds, mean-square convergence follows if no undamped mode of the isolated cloud has a nonzero quadrupole.
\end{abstract}
\maketitle\enlargethispage{9pt}

\section{Introduction and results}\label{intro}

Can the bodies of the Newtonian $N$-body problem be replaced by small clouds of freely moving particles? A cloud of fixed mass $m$ and radius $\epsilon$ needs internal speeds of order $\epsilon^{-1/2}$ to resist its own gravity. Its internal time scale is $\epsilon^{3/2}$. Over a fixed time it therefore undergoes about $\epsilon^{-3/2}$ internal oscillations while the tidal field of the other bodies changes. We ask whether it stays together, how accurately its centre follows the point orbit, and what the exterior gravitational field reveals of its structure.

The clouds are described by the gravitational Vlasov--Poisson system
\begin{equation}\label{vp}
 \partial_tF+v\cdot\nabla_xF+\nabla V\cdot\nabla_vF=0,\qquad
 V(t,x)=\int\frac{F(t,y,v)}{|x-y|}\,dy\,dv,\qquad F\ge0 .
\end{equation}
Smooth compactly supported data have global smooth solutions \cite{Pf}. Let $z_1,\dots,z_N$ solve
\begin{equation}\label{points}
 z_i''=\sum_{j\ne i}m_j\frac{z_j-z_i}{|z_j-z_i|^3},\qquad m_i>0,
\end{equation}
without collision on a compact interval $I=[0,T]$. No assumption is made on angular momentum. We place at $z_i(0)$, with velocity $z_i'(0)$, a stable spherical equilibrium of mass $m_i$ scaled to radius of order $\epsilon$. Section~\ref{seeds} describes these seeds.

\subsection*{Main results}
\smallskip\noindent\textbf{Confinement (Theorem~\ref{track}).} The clouds remain in balls of radius $C\epsilon$ about their centres $Z_i$ on all of $I$. Their phase-space densities stay within $O(\epsilon^3)$ of the seeds in scaled $L^2$, and $Z_i-z_i=O(\epsilon^5)$ in $C^2(I)$. This allows initial deformations of size $O(\epsilon^3)$.

\smallskip\noindent\textbf{Tidal response (Theorem~\ref{tidelimit}).} Let $T_i(t)$ be the tidal matrix of the other bodies at $z_i(t)$. For undeformed seeds the trace-free quadrupole of the $i$th cloud, divided by $\epsilon^5$, converges weakly in time to $\kappa_iT_i(t)$ with a number $\kappa_i>0$. The displacement $\epsilon^{-5}(Z_i-z_i)$ converges in $C^1(I)$ to the solution of an explicit linear equation. Equivalently, up to $o(\epsilon^5)$ the centres move according to the Lagrangian
\[
 \tfrac12\sum_im_i|x_i'|^2+\sum_{i<j}\frac{m_im_j}{|x_i-x_j|}+\frac{\epsilon^5}4\sum_i\kappa_i|T_i(x)|^2
\]
(Corollary~\ref{effective}). For undeformed binary data the exterior discrepancy is of exactly this order in the sense of Corollary~\ref{discrepancy}.

\smallskip\noindent\textbf{Convergence at every time (Theorem~\ref{oscillation}).} The energy of the oscillations about the weak limit tends to a constant fixed by the initial data. For undeformed clouds it is $\frac14\sum\kappa_i|T_i(0)|^2$ in units of $\epsilon^5$. For the family constructed by successive approximation in part (2) it vanishes in the limit, the quadrupoles divided by $\epsilon^5$ converge to $\kappa_iT_i$ uniformly on $I$, and $\epsilon^{-5}(Z_i-z_i)$ converges in $C^2(I)$.

\smallskip\noindent\textbf{Settling in the mean (Theorem~\ref{settling}).} An initially spherical cloud can retain oscillation energy even when its measured quadrupole follows the tide. We prove mean-square convergence if the isolated cloud has no undamped oscillation with a nonzero quadrupole. A scalar criterion characterizes this condition in the linearized equations. Apply a constant tide suddenly and average the squared departure from the static response over longer and longer times. The condition holds exactly when this average tends to zero.

\smallskip\noindent\textbf{Susceptibility (Theorem~\ref{suscept}).} The number $\kappa_i$ is determined by a radial equation that contains averages over the orbits of single particles in the seed. It is strictly smaller than the susceptibility of a fluid body with the same density. For the polytrope of index two we find $\kappa\approx0.0343\,R^5$, compared with $0.0493\,R^5$ for the fluid. Proposition~\ref{degrees} extends the static comparison to every degree $l\ge2$. Only the quadrupole enters the dynamical limit proved here.

\subsection*{Further results}
\smallskip\noindent\textbf{Divergence of the fourth derivative (Theorem~\ref{tidal}).} The trace-free quadrupole converges in $C^3(I)$ by Theorem~\ref{track}. For undeformed seeds its fourth time derivative at the initial instant equals $-\frac{28}{5}\epsilon^{-1}\sum k_iT_i+O(1)$, where $3k_i$ is twice the scaled internal kinetic energy. For binaries this tensor cannot cancel, so convergence fails in $C^4$.

\smallskip\noindent\textbf{Preparation (Theorem~\ref{jet}, Corollary~\ref{short}).} The velocities inside each cloud can be deformed, with the density unchanged, so that the exterior field and all its time derivatives agree with the point values at the initial instant to all algebraic orders in $\epsilon$. For one diagonal family this persists on time intervals of length $\epsilon^{3/2+\gamma}$, $\gamma>0$. By Theorem~\ref{tidelimit}, preparations of fixed order do not prevent the response on a fixed interval when the tide varies.

\subsection*{Method}
The stability input is the energy--Casimir method for isotropic steady states \cite{GR,Rein}. Here it is applied in the moving centre frame of each cloud, where the tide acts as a perturbation of size $\epsilon^3$. The confinement of every particle does not follow from $L^2$ stability and uses a separate estimate along characteristics. For the response we pass to the limit in the equation for the scaled deformation. The limit satisfies a stationary equation, which determines it up to functions that are invariant under the unperturbed motion. The projection onto these invariants is conserved, so the initial data determine the limit completely. We do not need decay of the fast oscillations.

\subsection*{Related work}
Campos, del Pino and Dolbeault \cite{CD} constructed rotating clouds of this type near collinear and other relative equilibria. Jang and Seok \cite{JS} studied uniformly rotating binary stars and galaxies. They obtained their asymptotic profiles and proved their orbital stability for solutions whose supports are assumed to stay confined. Theorem~\ref{track} concerns a different situation. The collision-free point orbits are arbitrary, any number of bodies is allowed, the time interval is fixed, and confinement is proved. Miao and Shahshahani \cite{MS} studied the tidal energy in the motion of two incompressible fluid balls with free boundaries, up to the first closest approach. The collisionless clouds considered here have no boundary equation, and their response is governed by the orbits of particles. Parmeshwar \cite{Par} constructed expanding $N$-body configurations of the Euler--Poisson system. Fr\"ohlich, Tsai and Yau \cite{FTY} obtained Newton's equations for the centres of well separated solitons of the nonlinear Hartree equation, the quantum analogue of \eqref{vp}. Those solitons are ground states, whereas a collisionless cloud carries a continuum of internal motions, which determine $\kappa$. In astrophysics the tidal Lagrangian above is standard for fluid stars, see \cite{FH}. A recent preprint \cite{Pal} computes the magnetic tidal response of a collisionless halo around a black hole from the linearized Vlasov equation.

Murali and Tremaine \cite[eqs.~(5), (15), (17)]{MT} derived the linear adiabatic response of an isotropic collisionless system and compared it with a barotropic fluid. In our potential convention their subtraction of the orbit average is the operator $1-\Pi$ in \eqref{uform}. They applied this analysis to a self-similar isothermal halo. Here the forcing comes from the other clouds in a nonlinear initial-value problem. For compact seeds we derive the projected law as a weak limit on a fixed interval, including a possible contribution from the initial data. We then compare the two integrated quadrupole susceptibilities at fixed density and compute the induced displacement of the centres. The comparison concerns this scalar coefficient, not a pointwise ordering of fields.

Undamped modes of linearized spherical models are studied in \cite{HRS}. Our weak limit requires no assertion of relaxation to equilibrium.

\subsection*{Organization}
Section~\ref{seeds} fixes the seeds. Sections~\ref{tides} and~\ref{confine} treat the fourth derivative and confinement, Section~\ref{prepare} the preparation, and Sections~\ref{response} and~\ref{kappa} the tidal response and the susceptibility. Section~\ref{general} proves lower bounds on internal speeds that show the scaling to be forced. Section~\ref{numerics} reports numerical tests and Section~\ref{open} lists open problems. A reader interested in the main results can pass from Section~\ref{confine} to Section~\ref{response}.

\section{Spherical seeds}\label{seeds}

Write $\mathcal V\rho(y)=\int\rho(y')/|y-y'|\,dy'$. For a nonnegative function $\varphi$ on $\R$ that vanishes on $(-\infty,0]$ put
\begin{equation}\label{G}
 G(q)=\int_{\R^3}\varphi\bigl(q-\tfrac12|w|^2\bigr)\,dw
     =4\pi\sqrt2\int_0^q\varphi(s)(q-s)^{1/2}\,ds\quad(q>0).
\end{equation}

\begin{lemma}\label{seedlemma}
Let $\varphi(s)=\sqrt s\,e^{-\sigma/s}$ for $s>0$. Given $m_1,\dots,m_N>0$ and sufficiently small fixed $\sigma>0$, there are radial functions $q_i$ with $q_i(0)=A_i>0$, strictly decreasing, with a first zero $R_i$ at which $q_i'<0$, such that
\[
 f_i(y,w)=\varphi\bigl(q_i(|y|)-\tfrac12|w|^2\bigr)
\]
is a smooth compactly supported steady state of \eqref{vp} with density $\rho_i=G(q_i)$, mass $m_i$ and potential $\mathcal V\rho_i=q_i-E_i$, $E_i<0$. The mass $-R_A^2q_A'(R_A)$ of the radial solution $q_A$ with central value $A$ has nonzero derivative in $A$ at each $A_i$.
\end{lemma}
\begin{proof}
Begin with $\varphi(s)=s_+^{1/2}$, so $G=c_0q_+^2$ with $c_0>0$. The radial equation
\[
 q''+2q'/r=-4\pi G(q),\quad q(0)=A>0,\quad q'(0)=0
\]
has a finite transverse first zero. While positive $q$ decreases, and $-q'\ge crq^2$ implies $q=O(r^{-2})$ if it stays positive forever. Yet any fixed positive interior mass gives $-q'\ge c'/r^2$ at large radii. Since $q\to0$ as $r\to\infty$, integration from $r$ to infinity gives $q\ge c'/r$, a contradiction. The scaling $q_A(r)=Aq_1(\sqrt Ar)$ shows that the mass at the first zero is a positive constant times $\sqrt A$, so its derivative in $A$ is positive.

For $\varphi(s)=\sqrt s\,e^{-\sigma/s}$ the integral \eqref{G} and its first derivative converge uniformly on bounded intervals as $\sigma\downarrow0$, by the integrable derivative kernel. Radial solutions and their derivatives in $A$ converge on finite intervals by the twice integrated equation with inner measure $r^2dr$. Transversality persists, so one small $\sigma$ realizes every $m_i$ with nonzero mass derivative by adjusting $A$. Outside its zero extend $q_i$ by $m_i/r-m_i/R_i$. Then $q_i=\mathcal V\rho_i+E_i$ with $E_i=-m_i/R_i$. The function $\varphi$ is smooth on $\R$ and the argument of $\varphi$ is an integral of the motion, so $f_i$ is a smooth steady state.
\end{proof}

We fix such a $\sigma$, small enough for the uses below, and the seeds $f_i$. The function $\varphi$ is strictly increasing and real analytic on $(0,\infty)$, and $G'(q)>0$ for $q>0$.

The system \eqref{vp} is invariant under the following scaling. If $f$ is a steady state of mass $m$, so is
\[
 \epsilon^{-3/2}f\bigl((x-Z)/\epsilon,\sqrt\epsilon\,(v-U)\bigr)
\]
in a frame moving with constant velocity $U$, and its support has radius of order $\epsilon$. For several clouds we transport the labels with the full field. For the $i$th cloud $Z_i(t)$ is its centre of mass, and we use the unit-scale variables
\begin{equation}\label{fast}
 y=(x-Z_i)/\epsilon,\qquad w=\sqrt\epsilon\,(v-Z_i'),\qquad \tau=t/\epsilon^{3/2} .
\end{equation}
If $F^{[i]}$ denotes the physical density of label $i$, write
\[
 F_i(t,y,w)=\epsilon^{3/2} F^{[i]}(t,Z_i+\epsilon y,Z_i'+\epsilon^{-1/2}w).
\]
Then $F_i\,dy\,dw=F^{[i]}\,dx\,dv$ and $\int yF_i=\int wF_i=0$ at every time by the definition of the centre and the continuity equation. We call $t$ slow time and $\tau$ fast time. The total second moment is $Q_\epsilon=\int xx^TF\,dx\,dv$ and that of the points is $Q_p=\sum_im_iz_iz_i^T$. The superscript $\TF$ denotes the trace-free part.

\section{The fourth derivative of the quadrupole}\label{tides}

We first place undeformed spherical seeds at the instantaneous positions and boost them. All exterior multipoles then agree with the point values at the initial instant. Their time derivatives do not.

\begin{theorem}[Divergence of the fourth derivative]\label{tidal}
Take distinct centres $z_i$ and arbitrary initial velocities $U_i$. For each choose a smooth compactly supported isotropic spherical steady state $f_i(y,w)$ of attractive Vlasov--Poisson with mass $m_i$, as in Section~\ref{seeds}. Initialize the sum of the translates
\[
 \epsilon^{-3/2}f_i((x-z_i)/\epsilon,\sqrt\epsilon(v-U_i)).
\]
Let $Q_p$ be the second moment of the point solution with the same initial data, and set
\[
 k_i=\tfrac13\int |w|^2 f_i\,dy\,dw,\quad
 c_i=\tfrac13\int |y|^2 f_i\,dy\,dw,\quad
 T_i=\sum_{j\ne i}\frac{m_j}{|z_i-z_j|^3}(3n_{ij}n_{ij}^T-I_3),
 \quad n_{ij}=\frac{z_i-z_j}{|z_i-z_j|}.
\]
At time zero the exterior potentials agree exactly, yet
\begin{align*}
 (Q_\epsilon-Q_p)''(0)&=2\epsilon^2\sum_i c_i T_i,\\
 (Q_\epsilon-Q_p)^{(4)}(0)&=-\frac{28}{5\epsilon}\sum_i k_iT_i+O(1).
\end{align*}
For two bodies the divergent tensor is nonzero even for radial infall from rest. Whenever the displayed leading tensor is nonzero there is no $C^4$ convergence of the trace-free quadrupoles on intervals containing the initial instant.
\end{theorem}

\begin{proof}
Label each component by its initial support and transport the labels. Let $Z_i$ be its actual centre of mass. At zero the shell theorem gives the external field of the other centres exactly. The mean value property for its harmonic components gives the point acceleration after averaging over the receiving ball. The centre velocities agree by symmetry. The self force cancels by antisymmetry.

For one component use variables $y=(x-Z_i)/\epsilon$, $w=\sqrt\epsilon(v-Z_i')$ and $\tau=t/\epsilon^{3/2}$. Write $\langle\cdot\rangle$ for integration against its transported mass, without division by mass. Its relative acceleration in fast time is $a_s(y)+B(\tau,y)$, with $a_s$ the self field at unit scale. If $g$ denotes the external physical Newtonian acceleration, then
\[
 B=\epsilon^2\{g(t,Z_i+\epsilon y)-\langle g(t,Z_i+\epsilon y)\rangle/m_i\}.
\]
At zero $B=\epsilon^3 T_i y+O(\epsilon^4)$ in fixed spatial norms. With $S=\langle yy^T\rangle$, $K_v=\langle ww^T\rangle$, $W=\langle y a_s^T\rangle$, and $D=\langle yB^T\rangle$, dots now denoting fast derivatives,
\[
 \ddot S=2K_v+2W+D+D^T .
\]
Here $W$ is symmetric by pair symmetrization. Initially $K_v=k_i I_3=-W$ by stationarity of the isolated seed. Angular orthogonality in the harmonic Taylor series of $g$ leaves just its linear term in $D$, giving $D=\epsilon^3 c_i T_i$ exactly. Multiplication by $\epsilon^2\epsilon^{-3}$ gives the first formula.

We detail the derivative bounds needed before differentiating twice more. At zero each centred density has zero first fast derivative, and its second fast derivative differs from the stationary value by $-\Div_y(\rho_i B)$, of size $O(\epsilon^3)$, by the first two moment equations. Here $\rho_i$ is the unit-scale spatial density. In the separated external kernels $Z_{j,\tau}=O(\epsilon^{3/2})$ and $Z_{j,\tau\tau}=O(\epsilon^3)$. Thus the external field evaluated in the moving chart has second fast derivative $O(\epsilon^3)$, also after a fixed number of spatial derivatives in the physical argument. The constant subtracted in $B$ drops out of $D$ by centring. It follows that $\ddot D=O(\epsilon^6)$, using the extra $\epsilon$ from subtracting the value at $y=0$. The same bounds on the twice differentiated averaged external force give $Z_i^{(4)}(0)=O(1)$ in slow time. First differentiation likewise bounds the slow jerk. These statements use only initial jets, with no uniform stability assumption.

Write $h=\epsilon^3$, $T=T_i$, $k=k_i$. Subtract the isolated stationary second derivatives. In $\ddot K_v$ the term $2\langle aa^T\rangle$, $a=a_s+B$, changes by $-4hkT+O(\epsilon^4)$. The two jerk terms change by $2hkT+O(\epsilon^4)$ since the density derivative vanishes, the partial time derivative of $B$ pairs with zero local current, and the convective derivative adds $hTw$. Hence
\[
 \ddot K_v=-2hkT+O(\epsilon^4).
\]
For $W$ use an independent mass copy and $d=y-\tilde y$. Then
\[
 W=-\tfrac12\iint dd^T |d|^{-3}\,d\mu\,d\tilde\mu .
\]
The changed second density derivative is exactly the first variation along displacement $B$. Thus in this integral differentiate the kernel once in direction $B(y)-B(\tilde y)=hTd+O(\epsilon^4|d|)$. This density argument avoids differentiating a singular force twice along individual particle pairs. The error is integrable against $|d|^{-1}$. The initial difference law is rotationally invariant. With $n=d/|d|$, normalized angular averaging gives
\[
 \operatorname{av}\{Tnn^T+nn^TT-3nn^T(n^TTn)\}
 =\left(\tfrac23-\tfrac6{15}\right)T=\tfrac4{15}T .
\]
Since $\iint |d|^{-1}\,d\mu\,d\tilde\mu=6k$ by the trace of $W$, we obtain $\ddot W=-4hkT/5+O(\epsilon^4)$. Combining gives $S^{(4)}_\tau=-28hkT/5+O(\epsilon^4)$. Returning to slow time multiplies by $\epsilon^{-4}$. The centre products in $Q_\epsilon=\sum_i(m_i Z_iZ_i^T+\epsilon^2 S_i)$ contribute only bounded fourth derivatives. For a binary the two tidal matrices are positive multiples of the same nonzero trace-free matrix, and both $k_i$ are positive.
\end{proof}

\begin{corollary}
For these binary data the exterior Newton potentials cannot converge with four time derivatives on every compact set away from the paths near time zero.
\end{corollary}
\begin{proof}
Take a fixed sphere enclosing the initial supports with a strict margin. For each parameter it encloses them on some interval about zero. Projection onto degree two of the potential on the sphere of radius $R$ is $3n^T Q_\epsilon^{\mathrm{TF}}n/(2R^3)$. Differentiate at zero before passing to the limit and use Theorem~\ref{tidal}.
\end{proof}

The divergence does not exclude deformed initial data with better behaviour. At second order a necessary correction is already visible. Keeping spherical density and the same local bulk velocity, the integrated internal velocity covariance in physical Newtonian variables must change by $-\epsilon^2 c_iT_i$ to cancel the individual tidal term. This is possible on one slice by the linear velocity map
$(I_3-\epsilon^3 c_i T_i/k_i)^{1/2}$ on the centred velocities. It preserves positivity and mass after push-forward. The change invalidates the stationarity cancellations used above, so it gives no conclusion at fourth order. Section~\ref{prepare} treats all orders together.

\section{Confinement along arbitrary collision-free arcs}\label{confine}

We now let the tide vary throughout the motion and work in the exact labelled centre frames \eqref{fast}. The energy--Casimir method for isolated systems is classical \cite{GR,Rein}, and orbital stability is known for a wider class of spherical models \cite{LMR}. We need a quantitative estimate with the translation fixed and a bound on every escaping characteristic.

\begin{theorem}[Confinement]\label{track}
Let $z_i$ solve \eqref{points} with strictly positive minimum separation on $I$. Let $f_i$ be the seeds of Section~\ref{seeds} with sufficiently small fixed $\sigma$. Take initial unit-scale distributions $f_i+h_i$ with $h_i$ smooth, supported in fixed compact subsets of $\{f_i>0\}$, of size $O(\epsilon^3)$ in supremum norm, and preserving mass, centre and mean velocity. Take initial centres and velocities $z_i(0)$, $z_i'(0)$. For all small $\epsilon$ the solution of \eqref{vp} satisfies, uniformly on $I$,
\begin{align*}
 &|x-Z_i|\le C\epsilon,\qquad |v-Z_i'|\le C\epsilon^{-1/2}
 \quad\text{on each labelled support},\\
 &\|F_i-f_i\|_{L^2_{y,w}}\le C\epsilon^3,\qquad
 \|Z_i-z_i\|_{C^2(I)}\le C\epsilon^5,\\
 &\|Q_\epsilon^{\TF}-Q_p^{\TF}\|_{C^3(I)}\le C\epsilon^{1/2}.
\end{align*}
Here $\sigma$ and the compact sets supporting the perturbations are independent of $\epsilon$. No uniform derivative bounds on $h_i$ are required. The spatial masses and currents converge weakly to the point masses and currents, uniformly in time. The exterior Newton potentials converge with all fixed spatial derivatives off the paths.
\end{theorem}

The proof occupies the rest of the section. We first prove two inequalities for one seed and drop the label. Put $E=\frac12|w|^2-\mathcal V\rho_f$, so that $f=\varphi(E_*-E)$ with $E_*=-m/R_*<0$, where $R_*$ is the radius of the seed. Write $\mathcal A=\{E<E_*\}$ and
\begin{equation}\label{beta}
 \beta=\varphi'(E_*-E)\ \text{on }\mathcal A,\quad\beta=0\text{ elsewhere},\qquad p=\int\beta\,dw=G'(q).
\end{equation}

\subsection*{The density form}
\begin{lemma}\label{density}
Let $\varrho$ be a function on $B_{R_*}$ with $\int\varrho^2/p<\infty$, zero mass and zero first moment. Then
\[
 \mathcal Q(\varrho)=\int\frac{\varrho^2}{p}\,dy-\int\varrho\mathcal V\varrho\,dy\ge0,
\]
with equality only for $\varrho=0$.
\end{lemma}
\begin{proof}
The map $\varrho\mapsto\varrho/\sqrt p$ puts the form on ordinary $L^2$ with a bounded integral operator, since $p$ is bounded and the Newton kernel locally square integrable. Finite angular truncations preserve the constraints once degrees zero and one are kept. Orthogonality and continuity therefore reduce the form to a convergent sum over degrees $l$.

\smallskip\noindent\emph{Degree zero.} Put $u(r)=4\pi\int_0^rs^2\varrho(s)\,ds$. Then $u(R_*)=0$ and
\[
 \mathcal Q(\varrho)=\int_0^{R_*}\Bigl(bu'^2-\frac{u^2}{r^2}\Bigr)dr,\qquad b=\frac1{4\pi r^2p}.
\]
Indeed the radial potential has derivative $-u/r^2$ and is zero outside by the mass constraint. Its Dirichlet integral divided by $4\pi$ gives the second term in absolute value. Let $q_A$ be the radial solution with central value $A$ and put $v=\partial_A(-r^2q_A')$, the derivative of the enclosed mass. Then $bv'=\partial_Aq_A$ and $(bv')'=-v/r^2$. We claim $v>0$ on $(0,R_*]$. Before the smoothing in Lemma~\ref{seedlemma} the enclosed mass is $\sqrt A\,\mu(\sqrt Ar)$ with $\mu$ nondecreasing and $\mu>0$ on $(0,\infty)$, so its derivative in $A$ is positive. For small smoothing positivity persists on closed intervals away from zero by the parameter convergence in Lemma~\ref{seedlemma}. Here are uniform bounds at both ends. Take $A$ in a compact neighbourhood of the unsmoothed central value, away from zero. Write $d=\partial_Aq_A$. The integral equations give $q_A=A+O(r^2)$ and $d=1+O(r^2)$ uniformly, since $G$ and $G'$ are uniformly bounded there. Thus on a common $[0,r_0]$ we have $d\ge1/2$ and $G'(q_A)\ge c>0$. Hence
\[
 v(r)=4\pi\int_0^r s^2G'(q_A(s))d(s)\,ds\ge (2\pi c/3)r^3 .
\]
Let $R_0$ be the unsmoothed radius at the limiting central value. Continue the equation with $G=0$ for $q\le0$. The unsmoothed $v$ is constant and positive beyond $R_0$. Its minimum on $[r_0,R_0+\delta]$ is positive, and uniform convergence there gives at least half this minimum for the adjusted seeds, including at the moving zero. No lower bound on $p$ at the surface is needed. A direct computation gives
\[
 bu'^2-\frac{u^2}{r^2}=bv^2\Bigl(\Bigl(\frac uv\Bigr)'\Bigr)^2+\Bigl(\frac{bv'u^2}{v}\Bigr)' .
\]
Integrate first on closed interior intervals, where $u$ is absolutely continuous. Then exhaust the open interval, using monotone convergence on the square. The boundary term vanishes at $R_*$, because $\partial_Aq_A$ is bounded there, $v>0$ and $u(R_*)=0$. It vanishes at zero, because $u=o(r^{3/2})$ by the weighted Cauchy--Schwarz inequality. In fact $|u(r)|^2\le(\int_0^r bu'^2)(\int_0^r b^{-1})=o(r^3)$ and $bv'/v=O(r^{-3})$. So $\mathcal Q\ge0$. Equality forces $u=cv$, and $u(R_*)=0$ gives $u=0$.

\smallskip\noindent\emph{Degree one.} Put $g=\varrho/\sqrt p$. The form becomes $\|g\|^2-\langle g,K_1g\rangle$ in radial variables with measure $r^2dr$, where
\[
 K_l(r,s)=\sqrt{p(r)p(s)}\,\frac{4\pi}{2l+1}\frac{r_<^l}{r_>^{l+1}} .
\]
Since $\nabla\rho_f=p\nabla q$ and $\mathcal V\nabla\rho_f=\nabla q$, the positive function $e=\sqrt p(-q')$ satisfies $K_1e=e$. Expanding the square and using $K_1e=e$ twice,
\[
 \|g\|^2-\langle g,K_1g\rangle=\tfrac12\iint K_1(r,s)e(r)e(s)
 \Bigl(\frac{g(r)}{e(r)}-\frac{g(s)}{e(s)}\Bigr)^2r^2s^2\,dr\,ds .
\]
All integrals converge absolutely, since $\iint K_1e(r)e(s)(g(r)/e(r))^2=\|g\|^2$. Equality forces $g=ce$. Then $\varrho$ is a directional derivative of $\rho_f$, whose first moment is a nonzero multiple of $m$ unless $c=0$.

\smallskip\noindent\emph{Degree $l\ge2$.} Since $r_</r_>\le1$, we have $0\le K_l\le\frac3{2l+1}K_1$ pointwise. Applying the preceding case to $|g|$ gives $\langle g,K_lg\rangle\le\frac35\|g\|^2$.
\end{proof}

\subsection*{A pinned energy inequality}
Let $\mathcal C(0)=0$ and $\mathcal C'=\varphi^{-1}$ on $[0,\infty)$. For $F\ge0$ with $\rho_F=\int F\,dw$ put
\[
 \mathcal H(F)=\int\bigl(\tfrac12|w|^2F+\mathcal C(F)\bigr)dy\,dw-\tfrac12\int\rho_F\mathcal V\rho_F\,dy .
\]

\begin{lemma}\label{coercive}
Fix a ball $B$ in phase space containing the support of $f$ and a number $M$. There are $\delta,c_*>0$ such that
\begin{equation}\label{pin}
 \mathcal H(F)-\mathcal H(f)\ge c_*\|F-f\|_2^2
\end{equation}
for all $F$ supported in $B$ with $0\le F\le M$, $\|F-f\|_2\le\delta$ and the mass and spatial centre of $f$. Moreover, for such $F$,
\begin{equation}\label{remainder}
 \int a(F,f)(F-f)^2\,dy\,dw\le\mathcal H(F)-\mathcal H(f)+\tfrac12\int\rho_{F-f}\mathcal V\rho_{F-f}\,dy,
\end{equation}
where $a(F,f)=\int_0^1(1-\theta)\mathcal C''(f+\theta(F-f))\,d\theta$.
\end{lemma}
\begin{proof}
We interpret the weighted square as zero when both entries vanish. The inverse of $\varphi$ is absolutely continuous up to zero on every bounded interval. Indeed its positive derivative integrates from $a>0$ to $b$ to the difference of the inverse values, and this formula passes to $a=0$ by monotone convergence. Thus the integral Taylor formula holds even on segments meeting zero. Enlarge $M$ to include $\|f\|_\infty$.
On $f>0$ we have $\mathcal C'(f)=E_*-E$. On $f=0$ we have $\mathcal C'(0)=0$ and $E\ge E_*$. Since $F-f$ has zero mass, expansion at $f$ gives
\[
 \mathcal H(F)-\mathcal H(f)=\int a(F,f)(F-f)^2+\int_{\{f=0\}}(E-E_*)F
 -\tfrac12\int\rho_{F-f}\mathcal V\rho_{F-f},
\]
and the second term is nonnegative. This is \eqref{remainder}. The function $\varphi'$ is positive on $(0,\infty)$, bounded on bounded sets, and tends to zero at zero. So $\mathcal C''=1/\varphi'(\varphi^{-1})$ has a positive lower bound $2c_0$ on $[0,M]$, hence $a\ge c_0$, and $\mathcal C''(0+)=\infty$.

Suppose \eqref{pin} fails. Then there are $F_n$ with $0<d_n=\|F_n-f\|_2\to0$ and $\mathcal H(F_n)-\mathcal H(f)\le d_n^2/n$. Put $g_n=(F_n-f)/d_n$. After passing to a subsequence, $g_n\rightharpoonup g$ in $L^2(B)$ and $F_n\to f$ almost everywhere. Put $a_n=a(F_n,f)$, with $a_n=n+c_0$ where $F_n=f=0$. This choice does not affect $a_ng_n^2$. Then $a_n\to a_\infty$ almost everywhere, where $a_\infty=1/(2\beta)$ on $\mathcal A$ and $a_\infty=\infty$ where $f=0$. For each $k$ the bounded functions $\min(a_n,k)^{1/2}$ converge almost everywhere, so $\min(a_n,k)^{1/2}g_n\rightharpoonup\min(a_\infty,k)^{1/2}g$ weakly in $L^2$. Lower semicontinuity and $k\to\infty$ give
\[
 \liminf_n\int a_ng_n^2\ge\int a_\infty g^2 .
\]
The left side is finite because the potential term divided by $d_n^2$ is bounded, as follows from the next two operator bounds. In particular $g=0$ where $f=0$. The velocity integral is bounded from $L^2(B)$ into spatial $L^2$ by the fixed velocity volume. The kernel of $\mathcal V$ is square integrable on the product of two spatial balls, so the potential terms converge. Dividing the identity above by $d_n^2$ we get
\[
 0\ge\tfrac12\int_{\mathcal A}\frac{g^2}{\beta}-\tfrac12\int\rho_g\mathcal V\rho_g\ge\tfrac12\mathcal Q(\rho_g),
\]
by the Cauchy--Schwarz inequality $\rho_g^2\le p\int g^2/\beta\,dw$. Both constraints pass to the limit because $1$ and the spatial coordinates belong to $L^2(B)$. A possible loss of norm in this weak limit is important here. Lemma~\ref{density} gives $\rho_g=0$, and then $g=0$. So the potential terms tend to zero and $\limsup\int a_ng_n^2\le0$. This contradicts $a_n\ge c_0$ and $\|g_n\|_2=1$.
\end{proof}

\subsection*{The interaction energy}
We argue by continuity in $t$. All constants below may depend on the prescribed arc, the fixed seeds and the fixed support and size bounds of the initial perturbations. They are independent of derivatives of those perturbations. The initial distributions are nonnegative for small $\epsilon$ by the positive minimum of each seed on its fixed perturbation set. Fix phase balls that contain $\{E\le E_*/2\}$ for each seed in their interior. Take $M>1+\max_i\|f_i\|_\infty$ and the initial velocity bound for the centres larger than $1+\max_i\|z_i'\|_\infty$. The labelled flow preserves the supremum of each scaled distribution, since the change of variables has constant Jacobian. Hence $\|\rho_{F_i}\|_\infty\le C M$ while the support condition holds. Suppose that up to some time the supports of the $F_i$ lie in these balls, $\|F_i-f_i\|_2\le\delta$, the centre velocities are bounded by a fixed constant and the separations are at least half of their minimum for the points. Put $D=\sum_i\|F_i-f_i\|_2$ and
\[
 P(Z,F)=\epsilon\sum_{i<j}\iint\frac{\rho_{F_i}(y)\rho_{F_j}(y')}{|Z_i-Z_j+\epsilon(y-y')|}\,dy\,dy',
 \qquad P_0=P(Z,f).
\]
By the shell theorem $P_0=\epsilon\sum_{i<j}m_im_j/|Z_i-Z_j|$. On a common spatial ball of radius $R$ and with minimum point separation $d$, impose $2\epsilon R<d/4$. Thus the entire Taylor segment stays at distance at least $d/4$ from the singularity. Write $\Delta_i=\rho_{F_i}-\rho_{f_i}$. The exact telescoping
\[
 \rho_{F_i}\rho_{F_j}-\rho_{f_i}\rho_{f_j}
 =\Delta_i\rho_{F_j}+\rho_{f_i}\Delta_j
\]
requires cancellation in just one variable in each term. Here $\|\Delta_i\|_1\le |\mathfrak B_i|^{1/2}\|F_i-f_i\|_2$ with $\mathfrak B_i$ the fixed phase ball. The density differences have zero mass and zero first spatial moment. For the first term expand in $\epsilon y$ at fixed $y'$, and for the second in $-\epsilon y'$ at fixed $y$. The constant and linear terms disappear even after up to two centre derivatives, by uniform bounds through four kernel derivatives. In particular
\begin{equation}\label{cross}
 |P-P_0|+|\partial_Z(P-P_0)|\le C\epsilon^3D .
\end{equation}
Multiply the conserved energy of \eqref{vp} by $\epsilon$ and add the Casimir integrals $\int\mathcal C(F_i)$, which are constant along the flow. In the variables \eqref{fast} this shows that
\[
 \sum_i\mathcal H(F_i)+\tfrac\epsilon2\sum_im_i|Z_i'|^2-P
\]
 is constant. The factor $\epsilon$ cancels the inverse radius in the self interactions and the squared velocity scale in the internal kinetic energies. The mixed kinetic term is zero since $\int w F_i=0$. The centres satisfy $\epsilon m_iZ_i''=\partial_{Z_i}P$, because the self force cancels. Here $\partial_Z$ holds both centred profiles fixed. In particular the derivative of the centre kinetic energy is $\partial_ZP\cdot Z'$, while $P_0'=\partial_ZP_0\cdot Z'$. Subtracting these derivatives, without estimating a time derivative of the profiles, gives
\begin{equation}\label{balance}
 \frac d{dt}\Bigl[\sum_i(\mathcal H(F_i)-\mathcal H(f_i))-(P-P_0)\Bigr]=-\partial_Z(P-P_0)\cdot Z' .
\end{equation}
At $t=0$ the bracket is $O(\epsilon^6)$. Indeed $h_i$ is supported strictly inside $\{f_i>0\}$, where $\mathcal C$ is smooth, and the linear term vanishes as in the proof of Lemma~\ref{coercive}. Integrate \eqref{balance}, use \eqref{cross} and take suprema over the time reached:
\[
 c_*\sup\sum_i\|F_i-f_i\|_2^2\le\sup\sum_i(\mathcal H(F_i)-\mathcal H(f_i))\le C(\epsilon^6+\epsilon^3\sup D) .
\]
Hence
\begin{equation}\label{excess}
 D\le C\epsilon^3,\qquad \mathcal H(F_i)-\mathcal H(f_i)\le C\epsilon^6 .
\end{equation}
Here $D^2\le N\sum_i\|F_i-f_i\|_2^2$ closes the quadratic estimate and each excess is nonnegative by \eqref{pin}. By \eqref{cross} the centre equations differ from \eqref{points} at $Z$ by $O(\epsilon^2D)=O(\epsilon^5)$. If $d$ is the minimum point separation, the force is Lipschitz between the two configurations by $|u/|u|^3-v/|v|^3|\le C_d|u-v|$ for $|u|,|v|\ge d/2$ (split at $|u-v|=d/4$). Gronwall with identical initial data and then the acceleration equation give $\|Z_i-z_i\|_{C^2}\le C\epsilon^5$.

\subsection*{The support}
An $L^2$ bound does not exclude a small escaping tail. To avoid using confinement in its own proof, take the first time any closed bootstrap bound is reached, including contact of the transported initial support with a phase-ball boundary, or $T$ if earlier. For each fixed $\epsilon$ these tests are continuous by smooth flow on the compact initial supports. The preceding estimates hold through this time. In particular the bounds on density used next come only from the trial balls and preservation of the supremum. Let $a_F=\nabla\mathcal V\rho_F$. Split the convolution with $|y|^{-2}$ at radius $r_0$, and use the bounded density inside and the $L^2$ difference outside. This gives $\|a_{F_i}-a_{f_i}\|_\infty\le C(r_0+Dr_0^{-1/2})$, which is $O(D^{2/3})=O(\epsilon^2)$ for $r_0=D^{2/3}$ when $D>0$, with zero field error if $D=0$. The two kernel bounds are $\int_{|x|<r_0}|x|^{-2}dx=4\pi r_0$ and $\int_{|x|>r_0}|x|^{-4}dx=4\pi/r_0$. The relative external acceleration in fast time is
\begin{equation}\label{Bext}
 B_i=\epsilon^2\Bigl\{g_i(t,Z_i+\epsilon y)-\frac1{m_i}\int g_i(t,Z_i+\epsilon y)\rho_{F_i}(y)\,dy\Bigr\}=O(\epsilon^3),
\end{equation}
where $g_i$ is the field of the other clouds. Along a characteristic the seed energy $E$ therefore changes at the rate $w\cdot(a_{F_i}-a_{f_i}+B_i)=O(\epsilon^2)$ in fast time. The fast length of $I$ is $T\epsilon^{-3/2}$, so the total change is $O(\epsilon^{1/2})$. Initially $E\le E_*$ on the support. Choose $\epsilon$ so that the total change is at most $\min_i |E_{*,i}|/4$. Thus the entire transported support, including its boundary, lies in $\{E\le3E_*/4\}$ for each seed. This compact set is strictly inside its trial ball since $E_*<0$ and the potential tends to zero at infinity. At the same time the $L^2$ distances are below $\delta/2$, the separations exceed $3d/4$ and the centre speeds are strictly below their trial bound by the $C^2$ estimate. All assumptions of the continuity argument have improved strictly, and it extends to $I$ with the classical existence theory \cite{Pf}.

\subsection*{Derivatives of the quadrupole}
Let $S=\int yy^TF\,dy\,dw$ for one cloud, $j=\int wF\,dw$, and let dots denote fast derivatives. We show that the trace-free part of $S$ and of its first three derivatives is $O(\epsilon^3)$. The seed has vanishing trace-free moments and vanishing current, so $\|j\|_{L^1}\le CD$.
\begin{enumerate}
\item[(0)] $S^{\TF}=\int(yy^T)^{\TF}(F-f)=O(D)$.
\item[(1)] $\dot S=\int(yj^T+jy^T)\,dy=O(D)$.
\item[(2)] $\ddot S=2K_v+2W+D_B+D_B^T$ with $K_v=\int ww^TF$, $D_B=\int yB^TF=O(\epsilon^3)$ and
\[
 W=-\tfrac12\iint\frac{dd^T}{|d|^3}\rho_F(y)\rho_F(\tilde y)\,dy\,d\tilde y,\quad d=y-\tilde y .
\]
The trace-free parts of $K_v$ and $W$ vanish for the seed. The kernel of $W$ is bounded by $|d|^{-1}$, which is locally integrable, so both differ from their seed values by $O(D)$.
\item[(3)] $\dot K_v=\int\{j(a_F+B)^T+(a_F+B)j^T\}\,dy=O(D)$, since the accelerations are bounded. By the continuity equation $\dot W$ is the integral of $j(y)\rho_F(\tilde y)$ against the gradient of the kernel, which is bounded by $C|d|^{-2}$. So $\dot W=O(D)$. Write $G_i(\tau,y)=g_i(t,Z_i+\epsilon y)$ and $C_i=\epsilon^2(G_i(\tau,y)-G_i(\tau,0))$. The discarded vector $B_i-C_i$ is independent of $y$ and $w$, so $D_B=\int y C_i^TF_i$ identically in time. For each other label $k$, set $A=\nabla\mathsf N$, $\mathsf N(x)=|x|^{-1}$ and $d_{ik}=Z_i-Z_k+\epsilon(y-y')$. The contribution to $\partial_\tau G_i$ at fixed $y$ is
\[
 \int DA(d_{ik})\bigl[\epsilon^{3/2}(Z_i'-Z_k')\rho_{F_k}(y')-\epsilon j_k(y')\bigr]dy' .
\]
This follows by integrating the continuity equation by parts. Separation bounds $DA,D^2A$, and subtraction at $y=0$ gains another $\epsilon$. Thus
\[
 \|C_i\|_\infty+\|\nabla_y C_i\|_\infty\le C\epsilon^3,\quad
 \|\partial_\tau C_i\|_\infty\le C\epsilon^3(\epsilon^{3/2}+\epsilon D).
\]
In $\dot D_B=\int [wC_i^T+y(\partial_\tau C_i+w\cdot\nabla_y C_i)^T]F_i$ the convective term need not cancel. Bounded velocity support gives $\dot D_B=O(\epsilon^3)$ directly.
\end{enumerate}
In slow time $Q_\epsilon=\sum_i(m_iZ_iZ_i^T+\epsilon^2S_i)$, and the $j$th derivative of $\epsilon^2S_i^{\TF}$ is $O(\epsilon^{5-3j/2})$. For $j\le3$ this is $O(\epsilon^{1/2})$. For the centres it remains to bound the third derivative. Differentiate the separated pair kernel before estimating. A moving centre costs only a bounded factor in slow time and the Taylor cancellation of \eqref{cross} persists for two centre derivatives. A differentiated density contributes $-\epsilon^{-3/2}\Div j$. After integration by parts one offset derivative supplies $\epsilon$ and $\int j=0$ removes the constant term of the differentiated kernel, supplying another $\epsilon$. Thus the slow derivative of $\epsilon^{-1}\partial_Z(P-P_0)$ is $O(\epsilon^2D)+O(\epsilon^{2-3/2}\|j\|_{L^1})=O(\epsilon^{7/2})$. Writing $\mathcal F$ for the point acceleration, the remaining derivative is $D\mathcal F(Z)Z'-D\mathcal F(z)z'=O(\epsilon^5)$ by the $C^2$ estimate and separation. Consequently $Z_i'''-z_i'''=O(\epsilon^{7/2})$. This proves the $C^3$ estimate.

The physical current of a cloud is $Z_i'$ times its density plus an internal part of total variation $O(\epsilon^{-1/2}D)$. The remaining limits in Theorem~\ref{track} follow, and the exterior estimate is the Taylor expansion used for \eqref{cross}. Theorem~\ref{tidal} shows why the argument stops at three derivatives. \qed

\section{Tidal preparation to arbitrary initial order}\label{prepare}

The density can remain exactly spherical on the initial slice. We deform the distribution in velocity, allowing an internal current of zero integral. The deformations depend on the positions and velocities of all bodies.

\begin{theorem}[Preparation]\label{jet}
In the setting of Theorem~\ref{track}, fix integers $L\ge2$, $K\ge1$. There are initial perturbations as in that theorem, with $\int h_i(y,w)\,dw=0$ for every $y$, such that for each homogeneous harmonic polynomial $H$ of degree $2\le l\le L$,
\begin{equation}\label{tests}
 \left.\partial_\tau^j\int H(y)F_i(\tau,y,w)\,dy\,dw\right|_{\tau=0}=0,\qquad 0\le j\le K .
\end{equation}
These are derivatives of the actual coupled solutions. For fixed $K,L$ the scaled perturbations $\epsilon^{-3}h_i$ converge as $\epsilon\downarrow0$ to smooth functions with support in a compact subset of $\{f_i>0\}$.

One diagonal family has, for all fixed $j,N$ and spatial multi-indices $\alpha$, on each compact set off the initial points,
\[
 \partial_x^\alpha\partial_t^j\Bigl(V_\epsilon-\sum_i\frac{m_i}{|x-z_i(t)|}\Bigr)_{t=0}=O(\epsilon^N).
\]
On that family the conclusions of Theorem~\ref{track} hold with a loss of $1/8$ in the three positive exponents $3,5,1/2$.
\end{theorem}

\subsection*{The linear tests}
Consider one seed and the isolated evolution, linearized at $f$. Put
\begin{equation}\label{stream}
 X=w\cdot\nabla_y+a\cdot\nabla_w,\qquad X_0=w\cdot\nabla_y,\qquad a=\nabla\mathcal V\rho_f .
\end{equation}
For a smooth observable $\phi$ that is polynomial in $w$, the weak form of \eqref{vp} shows that a perturbation $h$ of $f$ satisfies $\frac d{d\tau}\int\phi h=\int(A\phi)h$ to first order, with
\[
 A\phi=X\phi+\mathcal R\phi,\qquad
 \mathcal R\phi(y)=\int f(Y,W)\,\nabla_W\phi(Y,W)\cdot\nabla_Y\frac1{|Y-y|}\,dY\,dW .
\]
The seed is stationary, so the differential of the test \eqref{tests} at the seed is $h\mapsto\int(A^jH)h$.

Admissible variations are smooth, compactly supported in $\{f>0\}$, have zero density $\int h\,dw$ and zero momentum $\int wh$. Suppose a smooth function $\psi$ is annihilated by all of them. Test with $h=\sum_k\partial_{w_k}\chi_k$, where $\chi_k\in C_c^\infty(\{f>0\})$ and $\int\chi_k=0$. We find that each $\partial_{w_k}\psi$ is constant on the connected set $\{f>0\}$. So
\begin{equation}\label{annih}
 \psi(y,w)=\psi_0(y)+c\cdot w .
\end{equation}

\begin{lemma}\label{rank}
Let $H_{l,j}$ be homogeneous harmonic polynomials of degree $l$, for $2\le l\le L$ and $1\le j\le K$. If $\sum_{l,j}A^jH_{l,j}$ has the form \eqref{annih} on $\{f>0\}$, then all $H_{l,j}$ vanish.
\end{lemma}
\begin{proof}
\emph{Reduction to one degree.} The operator $A$ commutes with simultaneous rotations of $(y,w)$, and $\{f>0\}$ is invariant. Project the relation onto the type of degree $l\ge2$ under these rotations. The term $c\cdot w$ has type one and disappears. So for each $l$ we have $\sum_jA^jH_j=\psi_0(y)$ with $H_j=H_{l,j}$.

\smallskip\noindent\emph{Top terms.} The operator $X_0$ raises the degree in $w$ by one, $a\cdot\nabla_w$ lowers it by one, and $\mathcal R$ produces a function of $y$ alone. It annihilates functions of $y$ alone. For $1\le j\le l$ the part of $A^jH$ of highest degree in $w$ is $X_0^jH$, of degree $j$. For $j>l$ we have $X_0^jH=0$, and the part of highest possible degree $j-2$ contains exactly one factor that is not $X_0$:
\begin{equation}\label{top}
 \sum_{b=1}^{\min(l,j-1)}X_0^{j-1-b}(a\cdot\nabla_w X_0^bH)+X_0^{j-2}R_H,
 \qquad R_H=\mathcal R(X_0H) .
\end{equation}
Indeed $\mathcal RX_0^bH$ with $b\ge2$ leaves only $j-1-b<j-2$ factors $X_0$.

\smallskip\noindent\emph{Continuation outside the seed.} Each coefficient of a power of $w$ in $\sum_jA^jH_j$ is a smooth function of $y$ on all of $\R^3$, since $\rho_f\in C_c^\infty$. If such a coefficient vanishes for $|y|<R_*$, then all its derivatives vanish at $|y|=R_*$. For $|y|\ge R_*$ we have $a=-my/|y|^3$. The potential $R_H$ is harmonic there, decays, and has type $l$, so $R_H=c_lH(y)/|y|^{2l+1}$. Along each ray the coefficient is therefore a finite sum of powers of $|y|$. Such a sum with a zero of infinite order vanishes identically. So the relation between top coefficients continues to $|y|\ge R_*$, and there each homogeneous part vanishes separately.

\smallskip\noindent\emph{The constant $c_l$ is positive for $H\ne0$.} Expand $1/|Y-y|$ for $|y|>|Y|$ in solid harmonics of $Y$. For harmonic homogeneous polynomials $H,G$ the spherical mean of $\nabla H\cdot\nabla G$ equals $\frac12\Delta$ applied to the mean of $HG$. It vanishes for different degrees. More explicitly, choose real surface harmonics orthonormal for area measure and their solid extensions. The addition formula has coefficient $4\pi/(2l+1)$. The weighted gradient pairing of two degree-$l$ extensions is their surface inner product times $l(2l+1)\int_0^{R_*}\rho_f(r)r^{2l}\,dr$, by integration on the sphere. Thus $c_l=4\pi l\int_0^{R_*}\rho_f(r)r^{2l}\,dr>0$, independently of the mode. This coefficient comes from the perturbed self field.

\smallskip\noindent\emph{Descent.} We show $H_j=0$ by descending induction on the degree $d\ge1$ in $w$. Suppose all $H_j$ whose top degree exceeds $d$ vanish. The coefficient of degree $d$ in the relation is then the sum of $X_0^dH_d$, if $d\le l$, and of \eqref{top} with $j=d+2$, if $d+2>l$. Outside the seed the spatial degrees of homogeneity of these terms are
\[
 l-d,\qquad l-d-3,\qquad -1-l-d
\]
for $X_0^dH_d$, the sum in \eqref{top} and the last term of \eqref{top}. They are distinct because $l\ge2$. So $X_0^dR_{H_{d+2}}=0$. Then all derivatives of order $d$ of $c_lH_{d+2}/|y|^{2l+1}$ vanish, and this function is a polynomial. It decays, so $H_{d+2}=0$. Likewise $X_0^dH_d=0$ with $d\le l$ gives $H_d=0$. Every $j\le l$ occurs with $d=j$, and every $j>l$ with $d=j-2\ge1$.
\end{proof}

\subsection*{Construction for fixed order}
Choose a basis $H_\mu$ of the harmonic polynomials of degrees $2,\dots,L$. By Lemma~\ref{rank} and \eqref{annih}, the functionals $h\mapsto\int(A^jH_\mu)h$, $1\le j\le K$, are linearly independent on admissible variations. Choose finitely many admissible $h^{(\nu)}$ dual to them. For each body take the initial density $f_i+\sum_\nu c_{i\nu}h^{(\nu)}_i$, and let $J(c,s)$ with $s=\sqrt\epsilon$ be the vector of all derivatives \eqref{tests} with $j\ge1$. The derivatives with $j=0$ vanish identically.

In the centred equations the self field has no parameter. The relative external acceleration is \eqref{Bext}. The centres satisfy $\dot Z=s^3U$ and $\dot U=s^3$ times the averaged external acceleration. Differentiating the transport equation finitely often, and moving spatial derivatives of Newton convolutions onto their smooth densities, we see that $J$ is smooth in $(c,s)$ near zero. At $s=0$ the bodies decouple, so $J(0,0)=0$ and $J_c(0,0)=I$ by duality. Indeed the difference inside braces in \eqref{Bext} is a difference of evaluations at offsets $s^2y$ and $s^2y'$, averaged against the receiving label. Factoring $s^2$ by the fundamental theorem of calculus leaves smooth separated kernels. With the outside $s^4$ this gives $s^6$ even after any fixed number of fast differentiations, by recursion on the jets. The terms independent of these relative forces sum to zero at $c=0$ by stationarity. Thus $J(0,s)=O(s^6)$. The implicit function theorem gives a smooth solution $c(s)$ of $J(c(s),s)=0$ with $c(s)=O(s^6)$. So $\epsilon^{-3}c$ converges. The perturbed densities are nonnegative for small $\epsilon$ because the $h^{(\nu)}$ have compact support in $\{f>0\}$. They have the same density, mass, centre and mean velocity as the seeds.

\subsection*{The exterior field}
On a separated set expand
\[
 V_\epsilon(t,x)=\sum_i\int\frac{\rho_{F_i}(y)}{|x-Z_i-\epsilon y|}\,dy
\]
in $\epsilon y$ to degree $L$. Each homogeneous term is a harmonic polynomial in $y$. By \eqref{tests} and centring, the terms of degree $1$ to $L$ vanish with their first $K$ fast derivatives. The fast derivatives of the densities through order $K$ are bounded in every fixed spatial norm at $\tau=0$. So up to $K$ fast derivatives $V_\epsilon$ agrees at $\tau=0$ with the potential of points at $Z_i$ up to $O(\epsilon^{L+1})$. In the same way, expanding the separated pair kernel in both offsets, the centres satisfy the point equations up to $O(\epsilon^{L+1})$ with these derivatives. They start from the point data. A fast derivative of order $j$ becomes a slow derivative after multiplication by $\epsilon^{-3j/2}$. So the jets of $Z_i-z_i$ through order $K+2$ and those of the potential difference through order $K$ are $O(\epsilon^{L+1-3K/2})$.

\subsection*{The diagonal family}
Take $K=n$ and $L=4n+4$ for $\epsilon$ in successive intervals tending to zero, exhausting compact sets and spatial derivatives. Choose the thresholds so small that at stage $n$ the errors through index $n$ are below $\epsilon^n$, that $\|h_i\|_\infty\le\epsilon^{3-1/8}$, and that the initial excess in Lemma~\ref{coercive} is at most $\epsilon^{6-1/4}$. The last two conditions absorb the constants of stage $n$. The phase balls and supremum bounds are common to all stages. The proof of Theorem~\ref{track} gives $D=O(\epsilon^{3-1/8})$. The energy along characteristics changes by $O(\epsilon^{-3/2}D^{2/3})$, which still tends to zero since $\frac23(3-\frac18)>\frac32$. This proves Theorem~\ref{jet}. \qed

\begin{corollary}[A shrinking interval]\label{short}
For every fixed $\gamma>0$ the diagonal family can be chosen so that the estimate of Theorem~\ref{jet} for the exterior potential holds uniformly for $0\le t\le\epsilon^{3/2+\gamma}$.
\end{corollary}
\begin{proof}
At stage $n$ require in addition $\|h_i\|_{C^n}\le\epsilon^2$. Spatial derivatives of the self field are bounded by those of the density, moved onto the density in the convolution with the locally integrable kernel. Cross fields obey the same bounds by separation. Differentiating the transport equation once bounds the growth of the first derivative norm $M$ by $C(1+M)^2$. So on a fixed fast interval, independent of the stage, $M$ is bounded. There the higher derivatives satisfy linear inequalities with known lower norms, and time derivatives follow from the equations. Hence every fixed fast derivative of the exterior potential difference is bounded on this interval, with its spatial derivatives. Expand its $j$th fast derivative at zero through degree $k-1$. The coefficients are $O(\epsilon^N)$ for all $N$ by Theorem~\ref{jet}. In slow time the remainder is $O(\epsilon^{\gamma k-3j/2})$ for $t\le\epsilon^{3/2+\gamma}$. Choose $k$ large.
\end{proof}

\section{The tidal response and the motion of the centres}\label{response}

Theorem~\ref{jet} removes the tidal signal at one instant. On an interval of fixed length it returns, and its leading term can be computed. Write $\mathsf N(z)=1/|z|$ for the Newton kernel and let
\[
 T_i(t)=\sum_{j\ne i}m_j\nabla^2\mathsf N(z_i(t)-z_j(t))
\]
be the trace-free tidal matrix at $z_i(t)$, as in Theorem~\ref{tidal}. The trace-free second moment of the $i$th cloud about its centre is $\epsilon^5s_i^\epsilon(t)$, where
\begin{equation}\label{sdef}
 s_i^\epsilon=\int(yy^T)^{\TF}h_i^\epsilon\,dy\,dw,\qquad h_i^\epsilon=\epsilon^{-3}(F_i-f_i).
\end{equation}
By Theorem~\ref{track}, $h_i^\epsilon$ is bounded in $L^\infty(I;L^2)$. The moments $s_i^\epsilon$ may oscillate on the fast time scale, so we describe them by weak limits. For matrices $S$ and vectors $z\ne0$ write $S:\nabla^2\mathsf N(z)=3z^TSz/|z|^5$ when $\operatorname{tr}S=0$.

\begin{theorem}[Tidal response]\label{tidelimit}
Consider clouds as in Theorem~\ref{track} whose scaled initial perturbations $\epsilon^{-3}h_i$ converge in $L^2$ to some $h_i^0$ supported in a compact subset of $\{f_i>0\}$. This includes undeformed seeds, with $h_i^0=0$, and the preparations of fixed order in Theorem~\ref{jet}. There are numbers $\kappa_i>0$, depending only on the seeds, and constant trace-free matrices $S_i$, depending linearly on $h_i^0$ and zero for $h_i^0=0$, with the following properties as $\epsilon\downarrow0$.
\begin{enumerate}
\item The quadrupoles follow the tide on average:
\[
 s_i^\epsilon\ \rightharpoonup\ S_i+\kappa_iT_i\quad\text{weakly-$*$ in }L^\infty(I).
\]
\item The centres satisfy $\epsilon^{-5}(Z_i-z_i)\to\zeta_i$ in $C^1(I)$, where $\zeta_i(0)=\zeta_i'(0)=0$ and, with $\hat s_i=S_i+\kappa_iT_i$,
\begin{equation}\label{zeta}
 m_i\zeta_i''=\sum_{j\ne i}m_im_j\nabla^2\mathsf N(z_i-z_j)(\zeta_i-\zeta_j)
 +\tfrac12\sum_{j\ne i}\nabla\Bigl[(m_j\hat s_i+m_i\hat s_j):\nabla^2\mathsf N\Bigr](z_i-z_j).
\end{equation}
\item On compact sets off the orbits, with every fixed number of spatial derivatives,
\[
 \epsilon^{-5}\Bigl(V_\epsilon-\sum_i\frac{m_i}{|x-z_i|}\Bigr)\rightharpoonup
 \sum_i\Bigl\{-m_i\zeta_i\cdot\nabla\mathsf N+\tfrac12\hat s_i:\nabla^2\mathsf N\Bigr\}(x-z_i)
\]
weakly-$*$ in time. Specifically, pairing with any $L^1(I)$ function gives convergence uniformly on the compact set in each fixed spatial derivative.
\end{enumerate}
\end{theorem}

For undeformed seeds the limits are explicit in terms of the point orbits and the numbers $\kappa_i$. Section~\ref{kappa} computes $\kappa_i$ from the seed.

\begin{corollary}[Effective motion]\label{effective}
For undeformed seeds the limit $\zeta$ is the first variation at $z$, with respect to $\epsilon^5$, of the motion with Lagrangian
\begin{equation}\label{lagr}
 \mathcal L=\tfrac12\sum_im_i|x_i'|^2+\sum_{i<j}\frac{m_im_j}{|x_i-x_j|}
 +\frac{\epsilon^5}4\sum_i\kappa_i|T_i(x)|^2 ,\quad T_i(x)=\sum_{j\ne i}m_j\nabla^2\mathsf N(x_i-x_j).
\end{equation}
So the centres of the clouds agree with the solution of this $N$-body problem with the same initial data up to $o(\epsilon^5)$ in $C^1(I)$. For two bodies the additional term is $\frac32\epsilon^5(\kappa_1m_2^2+\kappa_2m_1^2)|x_1-x_2|^{-6}$, an attraction.
\end{corollary}
\begin{proof}
The derivative of $\frac14\sum_k\kappa_k|T_k|^2$ in $x_i$ is
$\frac12\sum_{j\ne i}\nabla[(m_j\kappa_iT_i+m_i\kappa_jT_j):\nabla^2\mathsf N](x_i-x_j)$, where $T_i,T_j$ are held fixed under the gradient and we used that $\nabla^2\mathsf N$ is even. This is the last term of \eqref{zeta} with $\hat s_i=\kappa_iT_i$. Smooth dependence of ordinary differential equations on parameters gives the statement on centres. For two bodies $T_1=m_2(3nn^T-I_3)/r^3$ and $|3nn^T-I_3|^2=6$.
\end{proof}

The Lagrangian \eqref{lagr} has the form used for static tidal deformation of stars in binary systems \cite{FH}. There the response coefficient comes from the static deformation of a fluid star. Here the Lagrangian is derived from \eqref{vp}, for bodies whose quadrupoles oscillate and need not converge at any single time.

\begin{corollary}[The discrepancy is of order $\epsilon^5$]\label{discrepancy}
Suppose that $T_i$ is not constant for some $i$, or that the seeds are undeformed and some $T_i$ does not vanish identically. The second condition always holds for two undeformed clouds. Then the exterior potentials do not agree with the point potential to $o(\epsilon^5)$ uniformly in time and in $C^1$ on all compact separated sets.
\end{corollary}
\begin{proof}
Otherwise the limit in part (3) vanishes. Apply this first on a countable collection of balls outside a sphere containing all paths. For almost every time the limiting harmonic function then vanishes throughout the exterior, hence by analyticity throughout space minus the finitely many instantaneous points. The dipoles have a different radial order from the quadrupoles. Its quadrupole terms at $z_i(t)$ give $S_i+\kappa_iT_i(t)=0$ for almost every $t$ and every $i$. Since $\kappa_i>0$, all $T_i$ are constant, and they vanish if $S_i=0$.
\end{proof}

We turn to the proof of Theorem~\ref{tidelimit}. We suppress the label until the last step.

\subsection*{The space and the operator}
Recall $\mathcal A$, $\beta$ and $X$ from \eqref{beta} and \eqref{stream}. Let $\mathcal X=L^2(\mathcal A,\beta\,dy\,dw)$ with inner product $\langle\cdot,\cdot\rangle$. The flow of $X$ preserves $E$, hence $\mathcal A$ and $\beta$, and it preserves $dy\,dw$. It acts on $\mathcal X$ by a unitary group. Let $\mathcal N$ be the closed subspace of invariant functions and $\Pi$ the orthogonal projection onto $\mathcal N$. Define
\[
 \mathcal Kg=\mathcal V\Bigl(\int\beta g\,dw\Bigr),\qquad \mathcal B=1-\mathcal K ,
\]
where functions of $y$ are regarded as functions on $\mathcal A$. The operator $\mathcal K$ is self-adjoint and compact, since its kernel $|y-y'|^{-1}$ is square integrable for the product measure. By the Cauchy--Schwarz inequality and Lemma~\ref{density},
\begin{equation}\label{Bpos}
 \langle\mathcal Bg,g\rangle\ge\mathcal Q\Bigl(\int\beta g\,dw\Bigr)\ge0
\end{equation}
if $\beta g$ has zero mass and zero first spatial moment. Equality holds only for $g=0$. Denote this closed subspace by $\mathcal X_0$. On $\mathcal X_0$ compress $\mathcal K$ by orthogonal projection back onto this subspace. A compact self-adjoint compression with unit Rayleigh supremum would have a unit eigenvector at one, contradicting strict positivity. Hence $\langle\mathcal Bg,g\rangle\ge c\|g\|^2$ on $\mathcal X_0$.

\begin{lemma}\label{invariants}
Functions $\eta(E,y\times w)$ with $\eta$ smooth and compactly supported in $\{E<E_*,\ y\times w\ne0\}$ are dense in $\mathcal N$.
\end{lemma}
\begin{proof}
\emph{The orbits.} Put $l=|y\times w|$ and $m(r)=4\pi\int_0^rs^2\rho_f(s)\,ds$. The effective potential $U_l(r)=-\mathcal V\rho_f(r)+l^2/(2r^2)$ has derivative $(rm(r)-l^2)/r^3$. Since $rm(r)$ is strictly increasing, $U_l$ has a unique critical point, a minimum. Every orbit in $\mathcal A$ stays in $q>0$, that is, in $r<R_*$. Let $E_0=-\mathcal V\rho_f(0)$. The pairs $(E,l)$ of noncircular orbits with $l>0$ form the connected open set
\[
 \Omega=\{E_0<E<E_*,\ 0<l<l_c(E)\}
\]
with $l_c$ continuous. Indeed the circular energy $E_c(r)=-\mathcal V\rho_f(r)+m(r)/(2r)$ increases from $E_0$ to $E_*+m/(2R_*)$, since $2E_c'=m/r^2+m'/r>0$. Hence $l_c(E)^2=r m(r)$ at the unique $r$ with $E_c(r)=E$. In particular only circular radii with $E_c(r)<E_*$ are needed. On this set there are two simple turning points $r_-<r_+$.

\smallskip\noindent\emph{Analyticity.} For $q>0$ substitute $s=qu$ in \eqref{G}. The integrand extends holomorphically to a small complex disc about any $q>0$ and is dominated there by an integrable function, because of the factor $e^{-\sigma/(qu)}$. So $G$ is real analytic on $(0,\infty)$, and the radial equation makes $q$ and $U_l$ analytic for $0<r<R_*$. Let $\Theta(E,l)$ be the increment of the azimuth in one radial period. Factor $2(E-U_l(r))=(r-r_-)(r_+-r)\,k(r)$ with $k>0$ analytic, and put $r=\frac12(r_-+r_+)-\frac12(r_+-r_-)\cos\theta$. This removes the square roots at the endpoints, and $\Theta$ and the radial period are analytic on $\Omega$.

\smallskip\noindent\emph{$\Theta$ is not constant.} Approach a circular orbit with $E_c(r)<E_*$ at fixed $l$. In the cosine substitution the factor $k$ tends uniformly to $U_l''(r)$ by the second divided-difference formula. Thus $2\int_0^\pi l/(r(\theta)^2\sqrt{k(r(\theta))})\,d\theta$ gives $\Theta\to2\pi\,\omega_c/\kappa_c$ with $\omega_c^2=m(r)/r^3$ and
\[
 \kappa_c^2=U_l''(r)=\omega_c^2+4\pi\rho_f(r).
\]
The density decreases strictly, so $4\pi\rho_f(r)<3m(r)/r^3$ and $\omega_c/\kappa_c>\frac12$ for $r>0$, with limit $\frac12$ as $r\downarrow0$. Hence $\Theta$ is not constant on $\Omega$. By analyticity each level $\{\Theta=2\pi c\}$ has measure zero, and so has the set where $\Theta/2\pi$ is rational.

\smallskip\noindent\emph{Conclusion.} Circular orbits, orbits with $l=0$ and orbits with rational $\Theta/2\pi$ have phase measure zero. On the remaining set we use as coordinates $E$, the vector $y\times w$, the radial phase, and the azimuth reduced by its periodic part. To see the disintegration, write $w=w_r n+w_\perp$ with $n=y/r$. In polar coordinates $dy\,dw=l\,dr\,dw_r\,dl\,d\omega(n)\,d\alpha$, where $\alpha$ is the direction of $w_\perp$. Rotation invariance replaces the last two measures by area on the unit normal to the orbital plane and azimuth in the plane. On the two radial branches $|dw_r|=dE/|w_r|$ at fixed $r,l$, and $dr/|w_r|$ gives elapsed radial time in absolute value. After integrating both angles and a full radial cycle this gives $8\pi^2 l P(E,l)\,dE\,dl$, with $P$ the radial period. The turning points are null sets and the endpoint singularities are integrable. Conditional on the integrals, radial time modulo $P$ and azimuth are uniform. Subtracting the periodic part of the azimuth preserves that measure. For fixed $E$ and $y\times w$ the flow is a linear flow on a two-dimensional torus with irrational frequency ratio. Impose invariance first at rational times on a common full-measure set of fibres, then use continuity of translations in fibre $L^2$. A square integrable invariant function is constant on almost every such torus, by its Fourier series. So it is a function of $(E,y\times w)$. Smooth compactly supported functions are dense in $L^2$ of the image measure.
\end{proof}

\subsection*{The limit equation}
By \eqref{excess}, \eqref{remainder} and the $L^2$ bound,
\[
 \int a(F,f)(h^\epsilon)^2\,dy\,dw\le C
\]
uniformly in $t$. Take a sequence $\epsilon\downarrow0$ along which $h^\epsilon\rightharpoonup h$ weakly-$*$ in $L^\infty(I;L^2)$. Since $F\to f$ uniformly in time in $L^2$, we may also assume convergence almost everywhere. The truncation argument in the proof of Lemma~\ref{coercive}, applied on $I$ times phase space with nonnegative weights in $t$, shows that
\[
 h=0\ \text{off }\mathcal A,\qquad h=\beta g,\qquad g\in L^\infty(I;\mathcal X).
\]
Explicitly, for any measurable $D_t\subset I$, apply the bounded truncated multipliers on $D_t\times B$ and then let the truncation tend to infinity. This yields $\int_{D_t}\int a_\infty h^2\le C|D_t|$. On the common zero set the multiplier can be assigned $1/\epsilon$ before truncation. Thus the bound is essential-uniform in time, without claiming that $h^\epsilon/\beta$ is defined outside the seed. The mass and the first moment of $h^\epsilon$ vanish, so $g(t)\in\mathcal X_0$ for almost every $t$.

Write $B=\epsilon^3b^\epsilon$ for the relative external acceleration \eqref{Bext}. By Taylor expansion, centring and the convergence of the centres, $b^\epsilon\to T(t)y=\nabla H_{T(t)}$ uniformly on the supports, where
\[
 H_T(y)=\tfrac12y^TTy .
\]
In fact $b^\epsilon=Dg_i(t,Z_i)y+O(\epsilon)$ on the fixed ball because the receiving label has zero first moment. The other labels have bounded mass and offsets $O(\epsilon)$, so $Dg_i(t,Z_i)=T_i(t)+O(\epsilon)$ by separation and the centre estimate. For each $t$ the field $b^\epsilon$ is the gradient of a smooth function $H^\epsilon_t(y)$. Insert $F=f+\epsilon^3h^\epsilon$ into the transport equation. Since $\nabla_wf=-\beta w$ and $\partial_\tau=\epsilon^{3/2}\partial_t$, division by $\epsilon^3$ gives
\begin{equation}\label{heq}
 \epsilon^{3/2}\partial_th^\epsilon+Xh^\epsilon-\beta X(\mathcal V\rho_{h^\epsilon}+H_t^\epsilon)
 +\epsilon^3\nabla_w\cdot\bigl[(\nabla\mathcal V\rho_{h^\epsilon}+b^\epsilon)h^\epsilon\bigr]=0 .
\end{equation}
On the fixed phase ball $\|\rho_{h^\epsilon}\|_2\le C\|h^\epsilon\|_2$. The gradient kernel cut off beyond the diameter of its spatial projection is in $L^1$. Young's inequality therefore bounds $\nabla\mathcal V\rho_{h^\epsilon}$ in local $L^2$, uniformly in time. Lifting to the bounded velocity ball and applying Cauchy--Schwarz gives a uniform $L^1$ bound for the nonlinear flux. Tested against a smooth function, the first term is $O(\epsilon^{3/2})$ after integration by parts in $t$, and the last is $O(\epsilon^3)$. The field term is a bounded linear map of $h^\epsilon$ on these balls, so its pairing passes to the limit by the adjoint map on tests. No product of two weak limits occurs. Since $X\beta=0$,
\begin{equation}\label{slowstationary}
 X(\mathcal Bg-H_{T(t)})=0\ \text{on }\mathcal A,\quad\text{that is,}\quad
 \mathcal Bg(t)-H_{T(t)}\in\mathcal N\ \text{for almost every }t .
\end{equation}

For the equivalence in \eqref{slowstationary}, divide locally by $\beta>0$ on $\mathcal A$. A countable dense set of compactly supported spatial and velocity tests gives a common full-measure set of times. At each such time transport a test by the smooth seed flow. Its support stays compactly inside $\mathcal A$ on bounded flow intervals. Differentiation of the pairing gives zero by the distributional equation. This proves invariance, with no assertion of differentiability of $g$.

\subsection*{The conserved part}
Let $\eta$ be a test function as in Lemma~\ref{invariants}. Then $X\eta=0$. Test \eqref{heq} with $\eta$. The second term vanishes. So does the third, exactly and for the true external field, because
\[
 \int\eta\beta\,X(\mathcal V\rho_{h^\epsilon}+H_t^\epsilon)=-\int(\mathcal V\rho_{h^\epsilon}+H_t^\epsilon)X(\eta\beta)=0 .
\]
The last term is $O(\epsilon^3)$. Therefore
\[
 \frac d{dt}\int\eta h^\epsilon\,dy\,dw=O(\epsilon^{3/2}),\qquad
 \langle g(t),\eta\rangle=\int\eta h^0\,dy\,dw\ \text{ for almost every }t .
\]
The integrated estimate includes the initial term and is uniform on $I$ for each fixed test. Since $\beta$ has a positive lower bound on the prescribed compact initial support, $h^0/\beta\in\mathcal X$. Use a countable dense family from Lemma~\ref{invariants} and continuity of the limiting pairings to obtain
\begin{equation}\label{conserved}
 \Pi g(t)=g_0:=\Pi(h^0/\beta)\quad\text{for almost every }t .
\end{equation}
In particular $\Pi g=0$ for undeformed seeds. This identity is exact for the limit. At positive $\epsilon$ we have only the preceding drift bound for each fixed smooth invariant. No spectral gap of the generator $X$ is used.

\subsection*{Solution of the limit equation}
Let $\mathcal S=\mathcal N^\perp\cap\mathcal X_0$. The functions in $\mathcal N$ are even under $(y,w)\mapsto(-y,-w)$ by Lemma~\ref{invariants}. So $\mathcal N$ is orthogonal to the coordinates $y_j$. It contains the constants, so $g_0$ has zero mean like $g(t)$. Hence $g_0\in\mathcal X_0$ and $u(t)=g(t)-g_0$ lies in $\mathcal S$. Pairing \eqref{slowstationary} with $v\in\mathcal S$ gives
\begin{equation}\label{loveidentity}
 \langle\mathcal Bu(t),v\rangle=\langle H_{T(t)},v\rangle+\langle\mathcal Kg_0,v\rangle,\qquad v\in\mathcal S .
\end{equation}
The projection could in principle lose a translation. To check compatibility, let $b_j=\partial_j\mathcal V\rho_f$. Then $\beta b_j=\partial_{y_j} f$, $\mathcal B b_j=0$, and $b_j\perp\mathcal N$ by simultaneous inversion. The residual $\mathcal Bg-H_T$ is orthogonal to $\mathcal S$ by \eqref{loveidentity}, so it is an invariant plus $c\cdot y$, since the constants belong to $\mathcal N$ and $y_j\perp\mathcal N$. Pairing with $b_j$ gives zero by self-adjointness and the parity of $H_T$. But $\langle y_k,b_j\rangle=-m\delta_{kj}$ by integration by parts, so $c=0$. By coercivity this has exactly one solution in $\mathcal S$. So $u(t)=u_{T(t)}+u_0$, where $u_T\in\mathcal S$ depends linearly on $T$ and is defined by
\begin{equation}\label{uT}
 \langle\mathcal Bu_T,v\rangle=\langle H_T,v\rangle,\qquad v\in\mathcal S,
\end{equation}
and $u_0$ does not depend on $t$ and vanishes if $h^0=0$. The limit $g$ is now determined, so the whole family converges and not only a sequence.

The map $T\mapsto\int(yy^T)^{\TF}\beta u_T\,dy\,dw$ commutes with rotations, since the seed, the flow, the conditions defining $\mathcal S$ and $\mathcal B$ do. The trace-free symmetric matrices form an irreducible representation of real type. So the map is multiplication by a number $\kappa$. Pairing with $T$ and using \eqref{uT} with $v=u_T$,
\begin{equation}\label{kappavar}
 \tfrac12\kappa|T|^2=\langle H_T,u_T\rangle=\langle\mathcal Bu_T,u_T\rangle .
\end{equation}
If $u_T=0$ then $H_T\perp\mathcal S$. The component of $\mathcal N^\perp$ of rotational type two lies in $\mathcal X_0$, and $H_T$ has type two, so $H_T\in\mathcal N$ and $XH_T=w\cdot Ty=0$ on $\mathcal A$. This forces $T=0$. So $\kappa>0$. This proves part (1) with
\[
 S=\int(yy^T)^{\TF}\beta(g_0+u_0)\,dy\,dw .
\]

\subsection*{The centres and the exterior field}
Restore the labels and insert $F_i=f_i+\epsilon^3h_i^\epsilon$ in the pair energy $\epsilon^{-1}P$ of Section~\ref{confine}. The terms without $h^\epsilon$ give the point interaction. In the terms linear in $h_i^\epsilon$ the density $\rho_j$ acts as a point, by the shell theorem. Mass and first moment of $h_i^\epsilon$ vanish and the kernel is harmonic, so
\[
 \iint\frac{\epsilon^3\rho_{h_i^\epsilon}(y)\rho_j(y')}{|Z_i-Z_j+\epsilon(y-y')|}\,dy\,dy'
 =\tfrac12\epsilon^5m_j\,s_i^\epsilon:\nabla^2\mathsf N(Z_i-Z_j)+O(\epsilon^6).
\]
With two factors $h^\epsilon$, subtract the constant and linear Taylor terms separately in each offset. The two second-order remainders cost $\epsilon^4$ in addition to $\epsilon^6$ and the scaled densities are bounded in $L^1$, giving $O(\epsilon^{10})$. All of this holds with derivatives in $Z$, uniformly in $t$. Put $\zeta_i^\epsilon=\epsilon^{-5}(Z_i-z_i)$, which is bounded in $C^2(I)$ by Theorem~\ref{track}. Subtracting \eqref{points} we find that $\zeta^\epsilon$ solves \eqref{zeta} with $\hat s_i$ replaced by $s_i^\epsilon$, up to an error $O(\epsilon)$. By compactness a subsequence converges in $C^1(I)$. In the equation integrated in time the moments $s_i^\epsilon$ enter linearly against continuous functions, so part (1) identifies the limit. It solves \eqref{zeta}, which has one solution with zero data. This proves part (2). Part (3) is the expansion
\[
 \int\frac{\rho_{F_i}(y)}{|x-Z_i-\epsilon y|}\,dy=\frac{m_i}{|x-Z_i|}+\tfrac12\epsilon^5s_i^\epsilon:\nabla^2\mathsf N(x-Z_i)+O(\epsilon^6)
\]
together with parts (1) and (2). After time testing, equicontinuity from one further spatial derivative and a finite net upgrade pointwise convergence to uniform convergence on each compact set. \qed

\subsection*{The energy of the oscillations and convergence at every time}
Theorem~\ref{tidelimit} allows the deformation to oscillate about its weak limit. We now show that the energy of this oscillation is an adiabatic invariant, fixed by the initial data. If it vanishes, the response converges uniformly in time.

Keep the setting of Theorem~\ref{tidelimit}. Let $G_i(t)=g_{0,i}+u_{0,i}+u_{T_i(t)}$ be the limit $g$ found above for the $i$th seed, so that $h_i^\epsilon\rightharpoonup\beta_iG_i$. Put $g_i^0=h_i^0/\beta_i$, so $g_{0,i}=\Pi_i g_i^0$. Since $G_i(0)$ has the same invariant projection, the difference belongs to the constrained space. Define
\begin{equation}\label{defect}
 \mathcal D_i=\tfrac12\langle\mathcal B(g_i^0-G_i(0)),\,g_i^0-G_i(0)\rangle\ge0 .
\end{equation}
Extend $G_i$ by zero off $\mathcal A_i$, write $\varrho_i=\int\beta_iG_i\,dw$, and define
\[
 \mathcal R_i^\epsilon(t)=\epsilon^{-6}\bigl(\mathcal H(F_i)-\mathcal H(f_i)\bigr)-\int(G_i-\mathcal V\varrho_i)h_i^\epsilon\,dy\,dw+\tfrac12\langle\mathcal BG_i,G_i\rangle .
\]
For a quadratic energy this would be $\frac12\langle\mathcal B(g_i^\epsilon-G_i),g_i^\epsilon-G_i\rangle$ with $g_i^\epsilon=h_i^\epsilon/\beta_i$.

\begin{theorem}[Energy of the oscillations]\label{oscillation}
For families satisfying Theorem~\ref{tidelimit}, as $\epsilon\downarrow0$ and uniformly for $t\in I$,
\begin{equation}\label{defectlimit}
 \sum_i\mathcal R_i^\epsilon(t)\longrightarrow\sum_i\mathcal D_i,\qquad
 \limsup_{\epsilon\downarrow0}\ \sup_{t\in I}\sum_i\|h_i^\epsilon(t)-\beta_iG_i(t)\|_2^2\le C\sum_i\mathcal D_i ,
\end{equation}
where $C$ depends only on the seeds.
\begin{enumerate}
\item For undeformed seeds $\mathcal D_i=\frac14\kappa_i|T_i(0)|^2$. If some $T_i(0)\ne0$, then $s_i^\epsilon$ does not converge to $\kappa_iT_i$ uniformly on $I$.
\item For the same seeds and orbits there is a separate family of smooth initial perturbations preserving mass, centre and mean velocity, with $\|h_i\|_\infty=O(\epsilon^3)$ and $f_i+h_i\ge0$. Each perturbation has compact support in $\mathcal A_i$, but no common compact subset of $\mathcal A_i$ is required as $\epsilon$ varies. For this family
\[
 \sup_{t\in I}|s_i^\epsilon(t)-\kappa_iT_i(t)|\to0,\qquad \epsilon^{-5}(Z_i-z_i)\to\zeta_i\ \text{in }C^2(I),
\]
with $\zeta$ the limit for undeformed seeds. The exterior expansion in Theorem~\ref{tidelimit}(3) then holds uniformly on $I$, with $S_i=0$.
\end{enumerate}
\end{theorem}

The quantity $\frac14\kappa|T|^2$ is the tidal term of the Lagrangian \eqref{lagr}. For initially undeformed clouds the sum of these initial terms is the limiting total oscillation energy in units of $\epsilon^5$. The estimate concerns the sum and does not require separate conservation for each cloud. A small but fixed approximation error in the initial response gives only a bound on the subsequent error. Part (2) takes this tolerance to zero with the radius. The theorem does not decide whether these oscillations are visible in the quadrupole at a fixed time $t>0$.

\begin{proof}
\emph{Bounds on $G$.} We drop the label. The functions $G(t)$ are bounded on $\mathcal A$, uniformly in $t$, and continuous in $t$ in supremum norm. Indeed $u_T=\Psi-\Pi\Psi$ with $\Psi=\mathcal Ku_T+H_T$, since $\mathcal Bu_T-H_T\in\mathcal N$ and $\Pi u_T=0$. In the same way $u_0=(1-\Pi)\mathcal K(u_0+g_0)$. The operator $\mathcal K$ maps $\mathcal X$ into bounded functions, and $\Pi$ does not increase the supremum. Finally $h^0/\beta$ is bounded, because $h^0$ is the $L^2$ limit of uniformly bounded functions and has compact support in $\{f>0\}$.

\smallskip\noindent\emph{Coercivity.} We show that there is $c>0$, depending on the seed, with
\begin{equation}\label{relcoercive}
 \mathcal R^\epsilon(t)\ge c\,\|h^\epsilon(t)-\beta G(t)\|_2^2-o(1)\quad\text{uniformly on }I .
\end{equation}
Write $a=a(F,f)$ as in \eqref{remainder} and $\alpha=1/(4a)$, with $\alpha=0$ where $F=f=0$. Then $\alpha\le1/(4c_0)$. Since $F\to f$ in $L^2$ uniformly in $t$, we have $\alpha\to\beta/2$ in measure uniformly in $t$, where $\beta=0$ off $\mathcal A$. The identity in the proof of Lemma~\ref{coercive}, divided by $\epsilon^6$, and completion of the square give, with $\delta=h^\epsilon-\beta G$,
\[
 \mathcal R^\epsilon=\int a\,(h^\epsilon-2\alpha G)^2+\epsilon^{-6}\int_{\{f=0\}}(E-E_*)F-\tfrac12\int\rho_\delta\mathcal V\rho_\delta+\int(\tfrac12\beta-\alpha)G^2 .
\]
The second term is nonnegative. In the first term the convention on $F=f=0$ is to set the integrand to zero. To justify uniform convergence in measure of $\alpha$, choose arbitrary $t_n\in I$ and $\epsilon_n\downarrow0$. Uniform $L^2$ control gives a subsequence along which $F\to f$ almost everywhere. On $f>0$ use continuity of the divided difference, and on $f=0$ use $\mathcal C''(0+)=\infty$ with the common-zero convention. The subsequence criterion gives the assertion. The last one tends to zero uniformly, since $G$ and $\alpha$ are bounded on a bounded set. Also $h^\epsilon-2\alpha G=\delta+(\beta-2\alpha)G$, and the second summand tends to zero in $L^2$. Let $\epsilon_n\to0$, $t_n\in I$ and $\delta_n\rightharpoonup\delta_0$ in $L^2$. As before $\delta_0$ vanishes off $\mathcal A$, its mass and first moment vanish, and the potential terms converge. By \eqref{Bpos} and the coercivity on $\mathcal X_0$ there is $\theta\in(0,1)$ with $(1-\theta)\|g\|^2\ge\langle\mathcal Kg,g\rangle$ on $\mathcal X_0$. Use the fraction $\theta$ of the first integral with $a\ge c_0$, and the rest with the lower semicontinuity in the proof of Lemma~\ref{coercive}. This gives
\[
 \liminf_n\bigl(\mathcal R^{\epsilon_n}(t_n)-\theta c_0\|\delta_n\|_2^2\bigr)\ge\tfrac{1-\theta}2\int_{\mathcal A}\frac{\delta_0^2}\beta-\tfrac12\int\rho_{\delta_0}\mathcal V\rho_{\delta_0}\ge0,
\]
up to subsequences, and \eqref{relcoercive} follows.

\smallskip\noindent\emph{The energy balance.} Restore the labels. By the expansion of the pair energy above, $P-P_0=\frac12\epsilon^6\sum_is_i^\epsilon:T_i(Z)+O(\epsilon^7)$, also after one derivative in $Z$. Since $Z=z+O(\epsilon^5)$ in $C^2(I)$, integration of \eqref{balance} gives, uniformly in $t$,
\[
 \sum_i\Bigl[\epsilon^{-6}\bigl(\mathcal H(F_i)-\mathcal H(f_i)\bigr)-\tfrac12s_i^\epsilon:T_i\Bigr]_0^t=-\tfrac12\int_0^t\sum_is_i^\epsilon:T_i'\,dt'+O(\epsilon).
\]
Here $\frac12s^\epsilon:T=\int H_Th^\epsilon$. By Theorem~\ref{tidelimit}(1) the right side converges to $-\int_0^t\sum_i\langle H_{T_i'},G_i\rangle dt'$. The convergence is uniform in $t$, because these integrals are equicontinuous. At $t=0$ the perturbation is supported where $f_i$ has a positive lower bound, so $a\to1/(2\beta)$ uniformly there and the bracket converges to $\frac12\langle\mathcal Bg^0,g^0\rangle-\langle H_{T(0)},g^0\rangle$, summed over the labels.

\smallskip\noindent\emph{The invariant part.} Put $\nu=G-\mathcal V\varrho-H_T$. By \eqref{slowstationary} its restriction to $\mathcal A$ is $\mathcal BG-H_T\in\mathcal N$. We claim that $\int\nu(t)h^\epsilon(t)\to\langle\nu(t),g_0\rangle$ uniformly on $I$. Since $\nu(t)$ depends affinely on the matrix $T(t)$, it suffices to treat a fixed $\nu$ on the common bounded phase ball containing all the supports. On this ball $\nu$ is bounded. All integrals over $\mathcal A^c$ below are restricted to the ball. Recall that $\int a(h^\epsilon)^2\le C$. Off $\mathcal A$ the integral of $|\nu h^\epsilon|$ is at most $C(\int_{\mathcal A^c}\nu^2\alpha)^{1/2}\to0$. On $\mathcal A$ choose $\eta$ as in Lemma~\ref{invariants} with $\|\nu-\eta\|\le\gamma$. The same inequality bounds the contribution of $\nu-\eta$ by $C\gamma+o(1)$. The pairing with $\eta$ differs from its initial value by $O(\epsilon^{3/2})$, and the initial value converges to $\langle\eta,g_0\rangle$. Let $\gamma\downarrow0$.

\smallskip\noindent\emph{The limit.} By definition $\mathcal R^\epsilon$ is the bracket in the energy balance minus $\int\nu h^\epsilon$ plus $\frac12\langle\mathcal BG,G\rangle$. Moreover $\langle\nu,g_0\rangle=\langle\nu,G\rangle=\langle\mathcal BG,G\rangle-\langle H_T,G\rangle$, since $G-g_0\perp\mathcal N$. Put $q(t)=\frac12\langle\mathcal BG,G\rangle-\langle H_T,G\rangle$. Then
\[
 q'=\langle\mathcal BG-H_T,G'\rangle-\langle H_{T'},G\rangle=-\langle H_{T'},G\rangle ,
\]
because $G'=u_{T'}\perp\mathcal N$. Hence $\sum_i\mathcal R_i^\epsilon(t)$ converges uniformly to the sum over the labels of
\[
 \tfrac12\langle\mathcal Bg^0,g^0\rangle-\langle H_{T(0)},g^0\rangle-q(0).
\]
With $d=g^0-G(0)\perp\mathcal N$ this equals $\langle\mathcal BG(0)-H_{T(0)},d\rangle+\frac12\langle\mathcal Bd,d\rangle=\mathcal D$. This is the first part of \eqref{defectlimit}. The second follows by summing \eqref{relcoercive}.

\smallskip\noindent\emph{Undeformed seeds.} Here $g^0=0$ and $G(0)=u_{T(0)}$, so \eqref{kappavar} gives $\mathcal D=\frac14\kappa|T(0)|^2$. For any index with $T_i(0)\ne0$, the discrepancy at $t=0$ is exactly $\kappa_i|T_i(0)|$ for every $\epsilon$. No such obstruction follows at a label where the initial tide cancels.

\smallskip\noindent\emph{Prepared seeds.} Set $u_i=u_{T_i(0)}$. For each integer $n\ge1$ choose smooth compactly supported functions $k_{i,n}$ on $\mathcal A_i$ of rotational type two, with
\[
 \|k_{i,n}-u_i\|_{\mathcal X_i}\le n^{-1},
 \qquad \sup_n\|k_{i,n}\|_\infty<\infty .
\]
Indeed $u_i$ is bounded by the first step of the proof. Cut it off on a compact exhaustion of the open set, then mollify inside that set. Dominated convergence for the cutoffs and ordinary $L^2$ approximation on each compact set give the weighted approximation, with bounded supremum norms. Project onto type two by averaging simultaneous rotations against the degree-two character times its dimension. This orthogonal projection fixes $u_i$ and has a fixed finite supremum-norm bound. The rotations of each compact support have compact union inside $\mathcal A_i$.

First hold $n$ fixed and take $h_i=\epsilon^3\beta_i k_{i,n}$. The mass and both first moments of the perturbation vanish by orthogonality to types zero and one. The positive minimum of $f_i$ on each support gives nonnegativity for sufficiently small $\epsilon$ at this stage. Theorems~\ref{track} and~\ref{tidelimit} and \eqref{defectlimit} apply with $n$ fixed. Since $\Pi u_i=0$, the invariant part $\Pi k_{i,n}$ has norm at most $1/n$. Coercivity in the stationary equation gives $\|u_{0,i}\|\le C/n$. Thus, writing $G_{i,n}$ for the stage limit,
\[
 \sup_I\|G_{i,n}-u_{T_i}\|\le C/n,\qquad
 \mathcal D_{i,n}\le C/n^2 .
\]
Here and below $C$ is independent of $n$ for these limiting bounds. By \eqref{defectlimit} the limit superior of $\sup_I\|h_i^\epsilon-\beta_i u_{T_i}\|_2$ is at most $C/n$. The same holds for $\sup_I|s_i^\epsilon-\kappa_iT_i|$ by Cauchy--Schwarz on the fixed phase balls of the confinement proof.

Choose $\epsilon_n\downarrow0$ with $\epsilon_{n+1}<\epsilon_n/2$. For all $0<\epsilon\le\epsilon_n$ at stage $n$, require positivity of the perturbed density wherever $f_i>0$, confinement, the preceding two errors at most $(C+1)/n$, and $\sup_I|\sum_i\mathcal R_i^\epsilon-\sum_i\mathcal D_{i,n}|\le1/n$ with the stage profiles. Also require the remainders in the scaled centre equation and the exterior expansion to be at most $1/n$, in the latter case on the first $n$ sets of a compact exhaustion off the paths through spatial derivative order $n$. These are finitely many requirements at each fixed stage, so its threshold exists.

Use stage $n$ on $(\epsilon_{n+1},\epsilon_n]$. The uniform bound on the $k_{i,n}$ gives the asserted size. The estimate on the quadrupoles gives uniform convergence and the total relative energy tends to zero. Subtraction of \eqref{zeta} with $S_i=0$ now gives a linear system for the displacement error with bounded coefficients, zero initial data and uniformly vanishing forcing. Gronwall gives $C^1$ convergence and the equation gives $C^2$ convergence. Substitution gives the stated exterior limit. This construction uses the fixed-support hypotheses only within each stage.
\end{proof}

\subsection*{Settling of undeformed clouds}
The defect in Theorem~\ref{oscillation} can persist even if the quadrupole converges in time mean. Only a specific part of the point spectrum can obstruct the following argument. Complexify $\mathcal X$, taking inner products linear in the first variable. A \emph{visible mode} is a type-two eigenvector $g$ in the domain of $X\mathcal B$ such that
\[
 X\mathcal Bg=i\lambda g,\qquad \lambda\in\mathbb R\setminus\{0\},
 \qquad \int (yy^T)^{\TF}\beta g\,dy\,dw\ne0 .
\]
A mode with vanishing integral is allowed. We do not know whether the seeds of Section~\ref{seeds} have visible modes.

\begin{theorem}[Settling in the mean]\label{settling}
In the setting of Theorem~\ref{tidelimit} suppose that no seed has a visible mode. Then, as $\epsilon\downarrow0$,
\begin{equation}\label{strongs}
 s_i^\epsilon\to S_i+\kappa_iT_i\ \text{in }L^2(I),\qquad
 \epsilon^{-5}(Z_i-z_i)\to\zeta_i\ \text{in }W^{2,2}(I),
\end{equation}
and the exterior expansion in Theorem~\ref{tidelimit}(3) converges in $L^2(I)$, uniformly on compact sets off the orbits with every fixed number of spatial derivatives. In particular, for every $\eta>0$ the set of times $t\in I$ with $|s_i^\epsilon(t)-S_i-\kappa_iT_i(t)|>\eta$ has measure tending to zero. This applies to undeformed seeds, with $S_i=0$.
\end{theorem}

\begin{proof}
We drop the label and write $\delta^\epsilon=h^\epsilon-\beta G$. Fix a symmetric trace-free matrix $E$ and put $\phi_0(y)=y^TEy$. Then $\int\phi_0\delta^\epsilon=(s^\epsilon-S-\kappa T):E$. We estimate this on windows of fixed length in fast time.

\smallskip\noindent\emph{The dual evolution.} Write $R=\mathcal R$ and let $A=X+R$ be the operator of Section~\ref{prepare}. Integration by parts and $X\beta=0$ give $R\phi=-\mathcal V\int\beta X\phi\,dw$, so $A\phi=\mathcal BX\phi$ on $\mathcal A$. For $\phi\in C^1$ the function $R\phi$ depends on $\phi$ on the support of $f$ only, and $\|R\phi\|_{C^1}\le C\|\phi\|_{C^1}$, by first integrating in $W$ to move the derivative to $f$, then moving a spatial derivative to the resulting density by integration in $Y$ (the remaining gradient kernel is locally integrable). The flow of $X$ is smooth and maps bounded sets to bounded sets in finite time. By iteration of Duhamel's formula $\phi_\theta=e^{\theta A}\phi_0$ exists and is bounded in $C^1$ on the fixed phase ball for $0\le\theta\le\Theta$, with a bound $C(\Theta)$.

Let $t,t+\epsilon^{3/2}\Theta\in I$. In the variable $\theta$, where $t$ advances by $\epsilon^{3/2}\theta$, equation \eqref{heq} reads
\[
 \partial_\theta h^\epsilon=-Xh^\epsilon+\beta X(\mathcal V\rho_{h^\epsilon}+H^\epsilon)-\epsilon^3\nabla_w\cdot[\cdots].
\]
Here $H^\epsilon-H_T=O(\epsilon)$ in $C^1$ after subtraction of a constant. By \eqref{slowstationary}, $\beta G$ satisfies the stationary equation with $H_T$ when tested with $C^1$ functions, and $\partial_\theta(\beta G)=O(\epsilon^{3/2})$. Test the difference with $\phi_{\theta-\theta'}$ at the time $\theta'$ and integrate over $0\le\theta'\le\theta$. The linear terms cancel, and the bounds on the flux after \eqref{heq} give, uniformly in $t$ and $\theta\le\Theta$,
\begin{equation}\label{window}
 \int\phi_0\,\delta^\epsilon(t+\epsilon^{3/2}\theta)=\int\phi_\theta\,\delta^\epsilon(t)+O_\Theta(\epsilon).
\end{equation}

\smallskip\noindent\emph{Reduction to $\mathcal X$.} Recall $\int a(h^\epsilon)^2\le C$ and $\alpha=1/(4a)\to\beta/2$ in measure, uniformly in $t$. Off $\mathcal A$ we have $\delta^\epsilon=h^\epsilon$ and $|\int_{\mathcal A^c}\phi_\theta h^\epsilon|\le C(\Theta)(\int_{\mathcal A^c}\alpha)^{1/2}\to0$. On $\mathcal A$ put $k=h^\epsilon-2\alpha G$. Then $\delta^\epsilon-k\to0$ in $L^2$ and $\int ak^2\le C$. Let $\hat g=k/\beta$ where $a\ge1/(4\beta)$ and $\hat g=0$ elsewhere in $\mathcal A$. So $\|\hat g\|^2\le4\int ak^2\le C$. The set where $a<1/(4\beta)$ has measure tending to zero, and there $|\int\phi_\theta k|\le C(\Theta)\|k\|_2$ times the square root of its measure. Hence, uniformly in $t$ and $\theta\le\Theta$,
\begin{equation}\label{reduced}
 \int\phi_\theta\,\delta^\epsilon(t)=\langle\phi_\theta,\hat g(t)\rangle+o_\Theta(1),\qquad\|\hat g(t)\|\le C .
\end{equation}
Since $\phi_\theta$ has type two we may replace $\hat g$ by its projection onto type two. We keep the notation.

\smallskip\noindent\emph{Time averages.} Let $\mathcal X_2$ be the complexified subspace of type two. On it $\frac25\le\mathcal B\le1$, by the bound $\mathcal K\le\frac35$ for this type, which follows from the case $l\ge2$ of Lemma~\ref{density}. Use the equivalent inner product $(g,g')=\langle\mathcal Bg,g'\rangle$. Since $\mathcal B^{1/2}$ is bounded and invertible and $X$ is skew-adjoint, $\mathcal B^{1/2}X\mathcal B^{1/2}$ is skew-adjoint on its natural domain. Hence $X\mathcal B$ is skew-adjoint for $(\cdot,\cdot)$ and $U(\theta)=e^{-\theta X\mathcal B}$ is unitary. On $\mathcal A$ we have $\phi_\theta=e^{\theta\mathcal BX}\phi_0$, and so
\[
 \langle\phi_\theta,\hat g\rangle=\langle\phi_0,U(\theta)\hat g\rangle=(\tilde\phi,U(\theta)\hat g),\qquad\tilde\phi=\mathcal B^{-1}\phi_0 .
\]
Let $P_0$ be the projection onto $\ker X\mathcal B=\mathcal B^{-1}\mathcal N\cap\mathcal X_2$, orthogonal for $(\cdot,\cdot)$, and split $\tilde\phi=P_0\tilde\phi+\tilde\phi'$.

For the first part let $n=\mathcal BP_0\tilde\phi\in\mathcal N$. Then $(P_0\tilde\phi,U(\theta)\hat g)=\langle n,\hat g\rangle$ for all $\theta$. Approximate $n$ in $\mathcal X$ by a function $\eta$ of Lemma~\ref{invariants}, projecting the approximant onto type two by rotation averaging. This preserves smoothness, invariance and compact support in the allowed region. Use real tests here, since all projections at zero commute with conjugation. By \eqref{reduced} with $\eta$ in place of $\phi_\theta$ and the conservation law, $\langle\eta,\hat g(t)\rangle=\int\eta h^\epsilon(t)-\langle\eta,G(t)\rangle+o(1)\to\langle\eta,g_0\rangle-\langle\eta,g_0\rangle=0$ uniformly in $t$. So $\langle n,\hat g(t)\rangle\to0$ uniformly on $I$.

For the second part consider the operator
\[
 M_\Theta=\frac1\Theta\int_0^\Theta(\,\cdot\,,U(-\theta)\tilde\phi')\,U(-\theta)\tilde\phi'\,d\theta .
\]
It is nonnegative, and its Hilbert--Schmidt norm satisfies
\[
 \|M_\Theta\|_{HS}^2=\frac1{\Theta^2}\int_0^\Theta\!\!\int_0^\Theta|(\tilde\phi',U(\theta-\theta')\tilde\phi')|^2\,d\theta\,d\theta' .
\]
The same vector $\hat g(t)$ works for all five components because the truncation in \eqref{reduced} is independent of the test. The function inside is the squared Fourier transform of the spectral measure of $\tilde\phi'$. The zero projection was removed. For every eigenvector $g$ of nonzero frequency, $(g,\tilde\phi)=\langle g,\phi_0\rangle=0$ by invisibility. Thus this scalar measure has no atoms. Equivalently, expanding the double integral against two copies of the spectral measure gives the kernel $|\Theta^{-1}\int_0^\Theta e^{i(\lambda-\xi)t}dt|^2$. It is bounded by one and tends to the diagonal indicator. The product measure gives the diagonal zero mass, so dominated convergence gives $\|M_\Theta\|_{HS}\to0$ as $\Theta\to\infty$. Therefore
\[
 \frac1\Theta\int_0^\Theta|(\tilde\phi',U(\theta)\hat g(t))|^2d\theta=(M_\Theta\hat g(t),\hat g(t))\le C\|M_\Theta\|_{HS},
\]
with no information on $\hat g(t)$ beyond its norm.

\smallskip\noindent\emph{Conclusion.} By \eqref{window}, \eqref{reduced} and these two estimates,
\begin{equation}\label{windowmean}
 \lim_{\Theta\to\infty}\limsup_{\epsilon\downarrow0}\ \sup_t\ \frac1\Theta\int_0^\Theta\bigl|(s^\epsilon-S-\kappa T)(t+\epsilon^{3/2}\theta)\bigr|^2d\theta=0 ,
\end{equation}
where $t$ and $t+\epsilon^{3/2}\Theta$ are in $I$. Tile $I$ by disjoint full windows, leaving a remainder of length at most $\epsilon^{3/2}\Theta$. The integrand is uniformly bounded there by Theorem~\ref{track}. First send $\epsilon$ to zero with $\Theta$ fixed, then let $\Theta$ grow. This proves the first part of \eqref{strongs}. The remaining statements follow, because $s^\epsilon$ enters the equation for $\zeta^\epsilon$ and the exterior expansion linearly, up to $O(\epsilon)$.
\end{proof}

\subsection*{A scalar criterion for each spherical seed}
One can test the entire visibility hypothesis using just one forcing direction. The following reduction applies to the exact linearized equation in fast time, without a discretization or spectral assumption.

\smallskip\noindent\textbf{Step response criterion.}
Fix any nonzero real symmetric trace-free $E$, set $H=H_E$ and $v=u_E$, and write $\|\cdot\|_B$ for the energy norm above. Let $g$ solve
\[
 g'+X\mathcal B g=XH,\qquad g(0)=0,\qquad
 r(t)=\frac{\langle g(t),H\rangle}{\langle v,H\rangle}.
\]
Then the absence of visible modes is equivalent to
\begin{equation}\label{stepcrit}
 \lim_{L\to\infty}L^{-1}\int_0^L |1-r(t)|^2\,dt=0 .
\end{equation}
In particular, it suffices to prove this along one unbounded sequence of lengths.

\begin{proof}
By \eqref{loveidentity} with $g_0=0$, $\mathcal Bv-H$ is invariant and $v\perp\mathcal N$ in the original metric. Thus $v=(1-P_0)\mathcal B^{-1}H$ and $X\mathcal Bv=XH$. In particular $\langle v,H\rangle=\|v\|_B^2=\kappa_f |E|^2/2>0$. It follows that $g(t)=v-U(t)v$, and
\[
 1-r(t)=(U(t)v,v)/\|v\|_B^2
       =\int e^{-it\lambda}\,d\mu_E(\lambda)
\]
for a probability measure with no atom at zero. Taking the modulus squared and integrating, the averaged exponential tends to the indicator of the diagonal and is bounded by one. Dominated convergence gives the limit $\sum_\lambda\mu_E(\{\lambda\})^2$, where $\mu_E(\{\lambda\})=\|P_\lambda v\|_B^2/\|v\|_B^2$ and $P_\lambda$ projects onto frequency $\lambda$. For such an eigenvector $b$ at nonzero frequency, $(b,v)=\langle b,H\rangle$. If this vanishes throughout the eigenspace, it also vanishes with $E$ replaced by any rotation of $E$, since rotations commute with both operators. These rotations span the real trace-free symmetric matrices by irreducibility of the degree-two harmonics. Hence the whole eigenspace is invisible. The converse follows by the same pairing.
\end{proof}

The spectral question for an isolated seed is studied separately in \cite{QM}. The numerical test in Section~\ref{numerics} samples finite times. It cannot verify \eqref{stepcrit}.
\section{The susceptibility}\label{kappa}

The number $\kappa=\kappa_f$ of a seed solves a radial problem. For a radial function $\psi$ and $(E,l)$ in the set $\Omega$ of Lemma~\ref{invariants}, let $\bar\psi(E,l)$ be the average of $\psi(r)$ over the radial period, and put
\[
 \mathcal M\psi(r)=\int\beta\,\bar\psi(E,|y\times w|)\,dw,\qquad|y|=r .
\]
A barotropic fluid body at rest with density $\rho_f$ and the same relation $\rho=G(q)$ has a static tidal response, with susceptibility $\kappa_{\rm fl}$ defined by the same moment.

\begin{theorem}[Susceptibility]\label{suscept}
The potential $\mathcal V\rho_{\beta u_T}+H_T$ has the form $\psi(r)\,n^TTn$ with $n=y/r$. The function $\psi$ is $C^1$ across $R_*$, is $O(r^2(1+|\log r|))$ at zero and satisfies
\begin{equation}\label{radial}
 \psi''+\frac2r\psi'-\frac6{r^2}\psi=-4\pi\Bigl(p\,\psi-\tfrac14\mathcal M\psi\Bigr)\ \text{on }(0,R_*),\qquad
 \psi(r)=\frac{r^2}2+\frac{3\kappa_f}{2r^3}\ \text{for }r\ge R_* .
\end{equation}
Without the term $\mathcal M\psi$ this is the fluid problem. Moreover
\begin{equation}\label{bound}
 0<\tfrac6{11}\kappa_{\rm fl}<\kappa_f<\kappa_{\rm fl}=\frac{2-\eta}{3(3+\eta)}R_*^5,\qquad
 \eta=\frac{R_*\psi_{\rm fl}'(R_*)}{\psi_{\rm fl}(R_*)} .
\end{equation}
\end{theorem}
\begin{proof}
Fix a nonzero symmetric trace-free $T$. Put $\Psi=\mathcal Ku_T+H_T$, a function of $y$. By equivariance under rotations $\Psi=\psi(r)n^TTn$ and $u_T$ has type two. So \eqref{uT} holds for all $v\in\mathcal N^\perp$, hence $u_T-\Psi=\mathcal Bu_T-H_T\in\mathcal N$. Since $\Pi u_T=0$,
\begin{equation}\label{uform}
 u_T=\Psi-\Pi\Psi .
\end{equation}
By the proof of Lemma~\ref{invariants}, $\Pi\Psi$ is the average of $\Psi$ over the torus of an orbit. Average first over the azimuth in the orbital plane. For a unit normal $\ell$ of the plane the mean of $n^TTn$ over the circle is $\frac12(\operatorname{tr}T-\ell^TT\ell)=-\frac12\ell^TT\ell$. So
\[
 \Pi\Psi=-\tfrac12\bar\psi(E,l)\,\ell^TT\ell,\qquad\ell=\frac{y\times w}{|y\times w|} .
\]
Now integrate $\beta\Pi\Psi$ over $w$ at fixed $y$. The weight depends on $w$ only through its radial component and $l$, so $\ell$ is uniformly distributed on the circle orthogonal to $n$, and the mean of $\ell^TT\ell$ is $-\frac12n^TTn$. Hence
\[
 \int\beta u_T\,dw=\bigl(p\psi-\tfrac14\mathcal M\psi\bigr)n^TTn ,
\]
and \eqref{radial} is Poisson's equation for $\Psi-H_T$. The exterior form follows from $\frac12\kappa_fT:\nabla^2\mathsf N(y)=\frac32\kappa_fn^TTn/r^3$.

We justify the radial boundary conditions. Initially $\rho_{\beta u_T}\in L^2$ with compact support. The potential is bounded and continuous on bounded sets by translation continuity of the truncated Newton kernel in $L^2$. Thus $\Psi$ and its conditional average are bounded on the seed. The displayed density formula then gives a bounded source, so the potential has continuous first derivatives by the same argument with the gradient kernel in $L^1$. At positive interior radii, orbit averages vary continuously at simple turning pairs by the substitution in Lemma~\ref{invariants}. For fixed $r$ the excluded radial, circular and cutoff velocities have measure zero. Use the torus formula at all simple pairs, including resonant ones as a choice of representative. On the common velocity ball the integrand is bounded uniformly by $\|\varphi'\|_\infty\|\psi\|_\infty$ for fixed smoothing, so dominated convergence gives continuity there. Put $D_2=p\psi-\mathcal M\psi/4$, extended by zero outside. The degree-two Newton kernel gives
\[
 \psi(r)-r^2/2=\frac{4\pi}{5}\left(r^{-3}\int_0^r s^4 D_2(s)\,ds
       +r^2\int_r^{R_*} D_2(s)\frac{ds}{s}\right),\quad 0<r<R_* .
\]
This proves the stated bound. A smooth quadratic expansion at the origin is unnecessary. Conversely a solution with these conditions reconstructs $u_T$ by \eqref{uform}. Indeed the difference from its Newton representation is harmonic of degree two, excludes the singular branch at zero and decays at infinity, hence vanishes. The variational uniqueness then fixes the radial solution.

By \eqref{uT} and \eqref{kappavar},
\[
 \tfrac12\kappa_f|T|^2=\max_{v\in\mathcal S}\bigl(2\langle H_T,v\rangle-\langle\mathcal Bv,v\rangle\bigr).
\]
The same maximum over $\mathcal X_0$ has a unique maximizer $u_{\rm fl}$ of type two. The residual $\mathcal Bu_{\rm fl}-H_T$ also has type two and is orthogonal to $\mathcal X_0$, so it vanishes. Thus $u_{\rm fl}=\Psi_{\rm fl}$ depends only on position. Its density $p\Psi_{\rm fl}$ linearizes $\rho=G(q)$ and the maximum equals $\kappa_{\rm fl}|T|^2/2$.

On type two we have $0\le\mathcal K\le(3/5)I$ by Newton energy positivity, velocity Cauchy--Schwarz and Lemma~\ref{density}. In particular
$u_{\rm fl}=\sum_{j\ge0}\mathcal K^j H_T$ in $\mathcal X$. In radial amplitude the kernel at degree two is nonnegative. Each term therefore has nonnegative amplitude, so $\psi_{\rm fl}\ge r^2/2$ first almost everywhere and then by continuity. Thus $\Pi u_{\rm fl}\ne0$ by the torus formula, since $\ell^TT\ell$ is nonzero on a set of normals of positive area. Completing the square gives
\[
 \tfrac12(\kappa_{\rm fl}-\kappa_f)|T|^2
 =\langle\mathcal B(u_{\rm fl}-u_T),u_{\rm fl}-u_T\rangle
 \ge\tfrac25\|\Pi u_{\rm fl}\|^2>0 .
\]

\smallskip\noindent\emph{A quantitative lower bound.}
Let $Y$ be the closed subspace of position-only functions of type two, with inclusion $J:Y\to\mathcal X$. Thus $J^*$ on type two takes the conditional velocity mean with weight $\beta/p$. Put $A=J^*\mathcal KJ$, $P=I-\Pi$, $C=J^*PJ$. For $b\in Y$ write $b=n^TD(r)n$ with $D(r)$ trace-free symmetric. The torus formula gives $\Pi Jb=-\ell^T\overline D\ell/2$. At fixed $E,l$ the normal is uniform and the spatial direction at each radial phase is marginally uniform by rotation invariance. Jensen's inequality in radial time then gives
\[
 \|\Pi Jb\|^2\le\tfrac14\|b\|^2,\qquad
 \tfrac34 I\le C\le I,\qquad 0\le A\le\tfrac35 I .
\]
These estimates extend from bounded amplitudes by density. For $x=J^*u_T$ and $h=J^*H_T$, the field depends only on the conditional velocity mean, so \eqref{uform} gives $x=C(h+Ax)$. For the fluid the same identity holds with $C=I$. Hence
\[
 I-A\le C^{-1}-A\le I-A+\tfrac13 I\le\tfrac{11}{6}(I-A).
\]
All operators here are strictly positive where inverted. Inversion reverses the inequalities, as follows by maximizing $2\langle h,v\rangle-\langle Lv,v\rangle$ for each positive invertible $L$. Pair the inverses with $h$ and use \eqref{kappavar} to obtain $\kappa_f\ge(6/11)\kappa_{\rm fl}$. No commutation of $A$ and $C$ is needed. Strictness of the lower bound follows from the next proposition, proved independently of this non-strict estimate.

Finally, $\psi=\frac{r^2}2+\frac{3\kappa}{2r^3}$ gives $\eta(\frac{R_*^2}2+\frac{3\kappa}{2R_*^3})=R_*^2-\frac{9\kappa}{2R_*^3}$ at $R_*$. Solving for $\kappa$ gives \eqref{bound}.
\end{proof}

\subsection*{Static forcing of arbitrary harmonic degree}
The two angular averages above are instances of the great-circle transform. Murali and Tremaine \cite{MT} found the odd-degree cancellation in the isothermal model. Here we quantify the comparison for the finite seeds of Section~\ref{seeds}. This is a result for a prescribed static harmonic in the projected equation. The time-dependent limit proved in Theorem~\ref{tidelimit} uses degree two only.

\begin{proposition}[Comparison in every degree]\label{degrees}
Let $l\ge2$, $H(y)=r^lY(n)$ a nonzero real solid harmonic and $u_H$ the solution of \eqref{uT} with $H_T$ replaced by $H$. Let $u_{\rm fl}$ solve the unrestricted type-$l$ equation $\mathcal B u_{\rm fl}=H$. Define
\[
 R_l=\frac{\langle H,u_H\rangle}{\langle H,u_{\rm fl}\rangle},\quad
 a_l=\frac3{2l+1},\quad b_l=P_l(0)^2,\quad
 B_l=\frac{(1-a_l)(1-b_l)}{1-a_l+a_lb_l},
\]
where $P_l(1)=1$ normalizes the Legendre polynomial. These ratios are independent of the choice of $Y$. For odd $l$, $u_H=u_{\rm fl}$ and $R_l=1$. For even $l$,
\begin{equation}\label{higher}
 B_l<R_l<1,\qquad
 0<1-R_l<\frac{b_l}{1-a_l+a_lb_l}.
\end{equation}
In particular $B_2=6/11$ and $R_l\to1$ uniformly over the stated seeds. No optimality is asserted.
\end{proposition}
\begin{proof}
The type-$l$ space belongs to $\mathcal X_0$. On it the velocity average of any function has angular degree $l$ or vanishes. Thus the argument of Lemma~\ref{density} gives, for every nonzero $v$ of that type,
\[
 0\le\langle v,\mathcal Kv\rangle<a_l\|v\|^2 .
\]
Indeed the spatial kernel satisfies $K_l=a_l(r_</r_>)^{l-1}K_1$. When the velocity integral is nonzero, the estimate with its absolute value is strict off the radial diagonal, which has product measure zero. When it vanishes the field form is zero. This proves invertibility and allows the fluid Neumann series. Rotational equivariance gives independence of $Y$ by irreducibility on the forcing space.

On degree $l$, averaging over the circle normal to $\ell$ multiplies the harmonic evaluated at $\ell$ by $P_l(0)$. This follows by equivariance and testing the zonal harmonic with pole $\ell$. Hence for $\Psi=H+\mathcal Ku_H=\psi(r)Y(n)$,
\[
 u_H=(I-\Pi)\Psi,\qquad
 \Pi\Psi=P_l(0)\bar\psi(E,|y\times w|)Y(\ell).
\]
Integrating over velocity gives a second copy of the same multiplier. In particular
\[
 \psi''+2\psi'/r-l(l+1)\psi/r^2
 =-4\pi(p\psi-b_l\mathcal M\psi).
\]
The exterior amplitude is $r^l+c r^{-l-1}$ for some $c$, with continuous value and derivative at the surface. The bounded-source Newton formula of degree $l$ gives $O(r^2)$ at zero for $l>2$ and the logarithmic bound above for $l=2$. These claims follow by integrating $s^{l+2}$ inside $r$ and $s^{1-l}$ outside, with respective prefactors $r^{-l-1}$ and $r^l$.

For odd degree the projection of any position-only input of this type vanishes. For even degree the fluid radial amplitude is at least $r^l$ by positivity of the radial kernel in its Neumann series. Thus $\Pi u_{\rm fl}\ne0$. The energy distance identity used for degree two proves $R_l<1$.

For the lower estimate use $J,A,C$ as above on type $l$. Write a bounded position-only input as $b=\sum_m b_m(r)Y_{lm}(n)$ in a real orthonormal basis for normalized area. Conditional on energy and angular momentum magnitude the normal is uniform. Consequently
\[
 \mathbb E(|\Pi Jb|^2\mid E,|y\times w|)
 = b_l\sum_m |\overline{b_m}|^2
 \le b_l\sum_m\overline{|b_m|^2}
 = b_l\mathbb E(|Jb|^2\mid E,|y\times w|).
\]
After integration and density this gives $(1-b_l)I\le C\le I$. Set $D=I-A$, $L=C^{-1}-A$, and $h=J^*H$. As before $J^*u_H=L^{-1}h$ and $J^*u_{\rm fl}=D^{-1}h$. For even $l$ and nonzero $v$,
\[
 \langle v,Lv\rangle\le\langle v,Dv\rangle+
 \frac{b_l}{1-b_l}\|v\|^2
 < B_l^{-1}\langle v,Dv\rangle .
\]
The strict step uses $\langle v,Dv\rangle>(1-a_l)\|v\|^2$. Test the maximum of $2\langle h,v\rangle-\langle v,Lv\rangle$ at $v=B_lD^{-1}h\ne0$. Its value there exceeds $B_l\langle h,D^{-1}h\rangle$. This proves \eqref{higher} without interchanging the operators. Finally
\[
 b_{2k}=\left(4^{-k}\binom{2k}{k}\right)^2
 =\frac1{\pi k}+O(k^{-2})
\]
by Stirling's formula. Thus $1-B_l=2/(\pi l)+O(l^{-2})$ along even degrees. This is an envelope for the deficit, not an asymptotic equality for the actual response.
\end{proof}

\subsection*{Removing the smoothing in the static coefficient}
For fixed mass, both susceptibilities converge to the corresponding static coefficients for $\varphi(s)=\sqrt{s_+}$ as $\sigma\downarrow0$. This passage concerns the radial problem alone. It gives no uniform dynamical stability estimate in $\sigma$.

To prove this, work on the rotational type-two subspace of a common phase ball in ordinary $L^2$, extending functions by zero outside the seed after multiplication by $\sqrt{\beta_\sigma}$. At $\sigma=0$ the weight is $1/(2\sqrt{E_*-E})$ on the interior. The orbit argument of Lemma~\ref{invariants} still applies there. The weights converge almost everywhere, and their integrals converge by uniform convergence of $p_\sigma=G'_\sigma(q_\sigma)$ on the common spatial ball. Integrating the minimum of the two weights by dominated convergence gives $L^1$ convergence and hence $L^2$ convergence of the square roots.

In these coordinates the field operator $K_\sigma$ has kernel
$\sqrt{\beta_\sigma(y,w)\beta_\sigma(y',w')}/|y-y'|$.
It converges in Hilbert--Schmidt norm. Away from the diagonal this follows from convergence of the square roots. The squared norm over $|y-y'|<a$ is $O(a)$ uniformly by the common bound on $p_\sigma$. Moreover $0\le K_\sigma\le 3/5$ as quadratic forms on type two, by positivity of Newton energy and the degree-two estimate in Lemma~\ref{density} applied after velocity integration. The same bound holds at zero by convergence.

Write $P_\sigma$ for the transported projection $1-\Pi_\sigma$, zero on the exterior. It converges strongly. Indeed on inputs $\sqrt{\beta_\sigma}b$ for smooth $b$ the outputs are $\sqrt{\beta_\sigma}(b-\Pi_\sigma b)$. At almost every interior phase point the limiting orbit has nonzero angular momentum and simple turning points. The two turning radii converge by transversality, and the regularized radial integrals converge by interior $C^2$ convergence of the potentials and the cosine substitution of Lemma~\ref{invariants}. In detail, the factored positive functions $k$ converge uniformly on the rescaled interval by the divided-difference formula with two endpoints. Averaging also over the plane angle on both branches therefore gives convergence of the torus averages. We use this version of the projection even on resonant null sets. The averages are bounded by $\|b\|_\infty$, so the outputs converge in $L^2$ by square-root convergence and domination with the limiting weight. Such limiting inputs are dense on the limiting interior. For inputs supported in the exterior use the shrinking measure of the symmetric difference of the supports, since the limiting energy surface has measure zero. Contractivity now gives strong convergence.

Consequently the series
\[
 \sum_{j\ge0}(P_\sigma K_\sigma)^j P_\sigma(\sqrt{\beta_\sigma}H_T)
\]
converges termwise with a common geometric tail. It represents $\sqrt{\beta_\sigma}u_T$ by \eqref{uform}. For the fluid omit the projections. Pairing with $\sqrt{\beta_\sigma}H_T$ proves convergence of both coefficients by \eqref{kappavar}. The radii converge as well, so division by $R_*^5$ preserves the limit.

In the usual normalization the fluid formula is that of the Love number $k_2=\frac32\kappa_{\rm fl}/R_*^5$. The strict ordering refers to this quadrupolar coefficient for the induced response. A nonzero initial invariant component can add the separate tensor $S$ of Theorem~\ref{tidelimit}.

\paragraph{Scope.}
Theorem~\ref{tidelimit} covers deformations of size $O(\epsilon^3)$. It does not cover the diagonal family of Theorem~\ref{jet}, where $\epsilon^{-3}h_i$ need not be bounded, or bodies with another internal scaling. Part (1) is a statement about time averages. Theorem~\ref{oscillation} gives convergence at every time for prepared clouds only.

\section{Lower bounds on internal speeds}\label{general}

The scaling \eqref{fast} gives internal speeds of order $\epsilon^{-1/2}$. The next theorem shows that no collisionless cloud can do better, whether or not it is close to an equilibrium. It applies to all smooth solutions of \eqref{vp} whose labelled parts stay in separated balls.

Let $F=\sum_{i=1}^N f_i$ with each nonnegative label $f_i$ transported by the full Vlasov field, and write $\rho_i=\int f_i\,dv$. Fix a closed time interval $I=[a,b]$ of positive length, label masses $m_i>0$, and define
\[
 c_i=m_i^{-1}\int x\rho_i\,dx,\qquad
 I_i=\int |x-c_i|^2\rho_i\,dx,\qquad
 K_i=\tfrac12\int |v-\dot c_i|^2 f_i\,dx\,dv.
\]
Here $I_i$ is a variance, not the time interval. Suppose the spatial supports are contained in $B(c_i,e)$ and the centres have mutual distances at least $d>0$, with $e<d/4$. The external field $a_i=\sum_{j\ne i}\nabla\mathcal V\rho_j$ is Lipschitz on $B(c_i,e)$ with constant $L$ depending only on $d$ and the masses: the Hessian of $1/|x|$ has operator norm $2/|x|^3$. Neither $L$ nor the estimates below depend on the profiles or their derivatives.

\begin{theorem}[Internal virial lower bound]\label{virial}
For every nonnegative $\psi\in C_c^\infty((a,b))$ with $\int\psi=1$, put $S_i=\sup_I I_i$. Then
\begin{equation}\label{virialineq}
 4\int\psi K_i\,dt\ \ge\ \frac{m_i^{5/2}}{\sqrt{2\int\psi I_i\,dt}}
       -\int |\psi''|I_i\,dt-2L\int\psi I_i\,dt
 \ \ge\ \frac{m_i^{5/2}}{\sqrt{2S_i}}-(\|\psi''\|_1+2L)S_i.
\end{equation}
In particular, if $|v-\dot c_i|\le V_i$ on phase support throughout $I$, then
\begin{equation}\label{speedradius}
 V_i^2\ge \frac{m_i}{2\sqrt2\,e}-\tfrac12(\|\psi''\|_1+2L)e^2.
\end{equation}
Let $\lambda>0$ be a second parameter. If $e\to0$ and $\lambda V_i\to0$, then $\lambda^2/e\to0$. If only $\lambda V_i\le C$, then $e\ge c\lambda^2$ for small $e$, with $c>0$.
\end{theorem}
\begin{proof}
Conservation of each label mass and integration of the transport equation give $m_i\dot c_i=\int v f_i$, and the self force in $m_i\ddot c_i$ vanishes by interchange of the two spatial variables. Differentiate $I_i$ twice. The internal contribution of the centre acceleration is zero because $\int(x-c_i)\rho_i=0$. Writing
\[
 U_i=\tfrac12\iint\frac{\rho_i(x)\rho_i(y)}{|x-y|}\,dx\,dy,
 \quad E_i=\int(x-c_i)\cdot(a_i(x)-a_i(c_i))\rho_i(x)\,dx,
\]
antisymmetrization gives $I_i''=4K_i-2U_i+2E_i$, and $|E_i|\le L I_i$. The integrals are finite for smooth compactly supported densities. For independent points drawn from the probability density $\rho_i/m_i$, their squared distance has mean $2I_i/m_i$. Jensen's inequality for $s^{-1/2}$ gives $2U_i\ge m_i^{5/2}/\sqrt{2I_i}$. Integrate the virial identity against $\psi$, integrate by parts twice (no endpoint terms), and apply Jensen once more in time. This proves \eqref{virialineq}. Since $S_i\le m_i e^2$ and $K_i\le m_i V_i^2/2$, \eqref{speedradius} follows. Multiply it by $\lambda^2$ to obtain both scaling conclusions. No orbit stability or assumed equilibrium entered the proof.
\end{proof}

\begin{corollary}[The source is not a point to all orders]\label{sourceflat}
In the setting of Theorem~\ref{virial}, consider a family with $e\downarrow0$, uniformly bounded centres, and at most polynomial growth of the relative kinetic energy, $\sup_I K_i=O(e^{-p})$ for some finite $p\ge0$. There are no smooth curves $z_i$ independent of $e$ for which
\[
 \int_a^b\!\int \Phi(t,x)\rho_i(t,x)\,dx\,dt
 -m_i\int_a^b\Phi(t,z_i(t))\,dt=O(e^n)
\]
for every $n$ and every smooth test compactly supported in $(a,b)\times\R^3$.
\end{corollary}
\begin{proof}
Choose a nonnegative time test $\chi$ equal to one on the support of $\psi$ and $\psi''$, and a spatial cutoff equal to one on the uniformly bounded supports and the compact arc. Test with $\chi(t)|x-z_i(t)|^2$ times this cutoff. The point contribution is zero. Since $I_i\le\int |x-z_i|^2\rho_i$, the integral $\int\chi I_i$ is $O(e^n)$ for every $n$. So are both error terms in \eqref{virialineq}. Its first term then grows faster than every fixed inverse power of $e$, contradicting the polynomial bound on $\int\psi K_i$.
\end{proof}

The corollary concerns the density as a distribution. It does not restrict the exterior field. A spherical density of any radius has exactly the point monopole outside its support, and the variance $I_i$ is invisible to harmonic exterior tests.

\section{Numerical tests}\label{numerics}

We computed $\kappa_f$ from the radial equation and tested two predictions with particle simulations of a single cloud. These runs use $\sigma=0$, whereas the dynamical theorems assume fixed $\sigma>0$. The seed is the polytrope $\varphi(s)=\sqrt s$, without the smoothing used in the proofs. The self-gravity of the perturbation keeps only its axisymmetric part of degree two. These computations do not enter the proofs.

\smallskip\noindent\textbf{The susceptibility from the radial equation.} We solved \eqref{radial} by a Galerkin method with up to nine even polynomials and $64\times64$ nodes in $(E,l)$. The result is
\[
 \kappa_f=0.0343\,R^5,\qquad\kappa_{\rm fl}=0.0493\,R^5 .
\]
Both values are stable to the digits shown when the basis and the grid are enlarged.

\smallskip\noindent\textbf{Higher degrees.}
For the same unsmoothed profile we also solved the static equations in Proposition~\ref{degrees}. In units $x=r/R$, use imposed amplitude $x^l$ and exterior amplitude $x^l+c x^{-l-1}$. Matching gives $R\psi'(R)+(l+1)\psi(R)=2l+1$. The coefficient $c$ is proportional to the pairing with the imposed solid harmonic by the Newton addition formula. Its ratio between the two models therefore gives $R_l$. We computed $c$ both as $\psi(R)-1$ and by the source integral against $x^l$. We used trial functions $x^l$ times polynomials in $x^2$, in a Jacobi basis. The columns give the number of basis functions and the number of nodes per orbital variable.
\begin{center}
\begin{tabular}{rrrr}
Degree & $B_l$ & $R_l$ (6, 32) & $R_l$ (9, 64)\\ \hline
2 & 0.54545 & 0.69583 & 0.69595\\
4 & 0.80292 & 0.90136 & 0.90141\\
6 & 0.87666 & 0.94623 & 0.94624\\
8 & 0.91064 & 0.96444 & 0.96444\\
10 & 0.93005 & 0.97409 & 0.97409\\
12 & 0.94257 & 0.97999 & 0.97999
\end{tabular}
\end{center}
Agreement across grids is a numerical check, without certified error bounds. These are static estimates for the unsmoothed model.

\smallskip\noindent\textbf{The susceptibility from particles.} We applied a tide of size $0.02\,m/R^3$, with both signs from the same particles, and averaged half the difference of the quadrupoles. Each value below is the mean over eight pairs of runs with $6\times10^4$ particles, with its standard error. Times are in units of $(R^3/m)^{1/2}$.

\begin{center}
\begin{tabular}{lll}
Tide & Averaging interval & $\kappa_f/R^5$\\[2pt]
switched on over 25 units & 25 to 35 & $0.0312\pm0.0021$\\
 & 35 to 50 & $0.0326\pm0.0011$\\
switched on at once & 0 to 10 & $0.0324\pm0.0005$\\
 & 10 to 30 & $0.0329\pm0.0013$\\
 & 30 to 50 & $0.0356\pm0.0014$
\end{tabular}
\end{center}
The two protocols probe sensitivity to the initial history. The projected static law gives a reference value, but Theorem~\ref{tidelimit} does not equate finite-window averages for the two protocols. The first interval after the sudden start contains the initial transient, and its average is lower. The first value after a sudden start is $3.8$ reported standard errors below $0.0343$. The particle average alone cannot separate a transient from systematic numerical error. The linear calculation at the same sampling times (p.~\pageref{matchedtimes}) predicts $0.032480$, within $0.4$ reported standard errors of the extended particle mean. This supports a start-up transient as an explanation. The other four values agree with $0.0343$ within $1.6$ standard errors.

\subsection*{Sensitivity to the start and averaging window}
We repeated the susceptibility experiment for 80 dynamical times. Each row below uses six independent random seeds, with identical initial particles for both signs and both starts within each seed. For the slow start the amplitude follows a squared sine up to time 25 and then stays fixed. The sudden protocol uses the full amplitude immediately. We report the mean across seeds and its sample standard error. Each realization contributes one average per window. Successive times along one realization are correlated and are never counted as independent samples.

\begin{center}
\small
\begin{tabular}{rrccc}
Particles & Steps per unit & Sudden $[0,10)$ & Sudden $[25,80)$ & Slow $[25,80)$\\ \hline
30,000 &25& $0.03388\pm0.00073$ & $0.03302\pm0.00152$ & $0.03433\pm0.00134$\\
30,000 &50& $0.03390\pm0.00073$ & $0.03409\pm0.00119$ & $0.03406\pm0.00165$\\
80,000 &25& $0.03230\pm0.00044$ & $0.03550\pm0.00091$ & $0.03581\pm0.00095$
\end{tabular}
\end{center}
To compare time steps we retained the original left-endpoint sampling interval of $0.2$ at both resolutions. For 80,000 particles the early mean is about $4.5$ sample standard errors below the static reference $0.0343$. On these same six samples doubling the number of integration steps per unit changes the early mean by $-0.000013\pm0.000012$. Halving the forcing amplitude at the original step changes it by $+0.000025\pm0.000016$. Replacing the left sum by trapezoidal averaging gives $0.03269\pm0.00045$. Thus the sampling convention explains part of the gap. Neither step refinement nor weaker forcing removes it.

At 80,000 particles the paired slow-minus-sudden difference on $[25,80)$ is $0.00031\pm0.00059$. On $[50,80)$ the means are $0.03618\pm0.00102$ for the slow start and $0.03622\pm0.00133$ for the sudden start. Agreement between starts does not ensure agreement with the static value. In particular, the changes with particle count are not monotone evidence of convergence. The standard errors measure variation across preparations only. The finite time, radial regularization, angular truncation and unsmoothed seed limit the comparison. These experiments do not demonstrate phase mixing.

The extended run uses the same leapfrog update and ordered radial sums as the original script. A compiled implementation sorts within radial bins without replacing radii by bin centres. For 2,000 particles over six time units the maximum absolute difference in the normalized response from the original implementation was below $2\times10^{-12}$ for both protocols.

\smallskip\noindent\textbf{The coefficient $-28/5$.} We followed the linear response to a constant tide $T=\operatorname{diag}(-\frac12,-\frac12,1)$ for $0.6$ time units and fitted the even Taylor coefficients of the quadrupole. Ten runs with $2\times10^5$ particles each gave
\[
 \frac{S''(0)}{2c}=0.9996\pm0.0004,\qquad\frac{S^{(4)}(0)}k=-5.590\pm0.021 .
\]
Theorem~\ref{tidal} predicts $1$ and $-5.6$.

\subsection*{Linear response to a sudden tide}
We used the unsmoothed polytrope and expanded the potential in six radial functions, with $90\times90$ quadrature nodes in energy and angular momentum and radial Fourier indices $-6$ through $6$. For the field energy matrix $K$ and linear density response matrix $D(z)$, we scanned the smallest singular value of $I-K^{-1/2}D(\lambda+i\eta)K^{-1/2}$. On the grid $0.05,0.10,\ldots,7.45$ the minima were $0.433,0.385,0.359$ at frequencies $3.40,3.40,3.45$ for $\eta=0.1,0.05,0.025$, respectively. On the grid from $7.5$ to $39.75$ in steps of $0.25$ the minimum at $\eta=0.05$ was $0.863$. Frequencies are in inverse dynamical units. A broadened finite matrix can miss an eigenfrequency. These minima give no lower bound for the continuum operator.

The same orbital expansion gives a convolution equation for the linearly perturbed potential. We integrated it with the trapezoidal rule at step $0.02$. The table reports the normalized response of \eqref{stepcrit} on half-open intervals. RMS denotes the root mean square of $1-r$.
\begin{center}
\begin{tabular}{lrrrrrr}
Interval & 0--10 & 10--20 & 20--30 & 30--40 & 40--50 & 50--60\\ \hline
Mean & 0.9569 & 1.0235 & 1.0062 & 1.0033 & 1.0021 & 1.0010\\
RMS & 0.3119 & 0.0323 & 0.0080 & 0.0043 & 0.0028 & 0.0017
\end{tabular}
\end{center}

\smallskip\noindent\textbf{Matching the sampling times.}\label{matchedtimes} The static value in this calculation is $0.03429861$. Multiplying by the mean of $r$ over the first 500 samples gives $0.032822$. The particle runs instead use $t=0,0.2,\ldots,9.8$. Retaining every tenth linear sample gives $0.032480$ ($0.032479$ with $45\times45$ orbital nodes). The original 60,000-particle value was $0.0324\pm0.0005$. Below we compare the six 80,000-particle preparations with the linear response under two common quadrature rules. The trapezoidal rule includes $t=10$.
\begin{center}
\begin{tabular}{lrrr}
Rule & Linear & Particles & Difference in standard errors\\ \hline
Left endpoints & 0.032480 & $0.032305\pm0.000439$ & $-0.40$\\
Trapezoidal & 0.032860 & $0.032695\pm0.000450$ & $-0.37$
\end{tabular}
\end{center}
The early average includes the transient after the tide is switched on. The differences use the particle mean minus the linear value. Both rows use the same realizations. The comparison supports a transient contribution to the early deficit relative to the static prediction. It does not bound the numerical bias of either scheme. The late RMS and the spectral scan do not verify the infinite-time criterion for any smooth seed.

\section{Open problems}\label{open}

\begin{enumerate}
\item Determine whether any smooth seed in Section~\ref{seeds} has a visible quadrupole mode. The spectral analysis \cite{QM} restricts possible eigenfrequencies but leaves their exclusion open. Even if the condition of Theorem~\ref{settling} holds, the error in \eqref{window} depends on the fast window length. Pointwise convergence at fixed positive macroscopic times remains open.
\item It remains to derive a dynamical expansion beyond $\epsilon^5$, with susceptibilities for higher multipoles and, at higher orders, nonlinear and dissipative terms. We have identified only the first term.
\item On time intervals that grow as $\epsilon\downarrow0$ the corrections to the orbits accumulate. Corollary~\ref{effective} is proved on a fixed interval only.
\end{enumerate}

\smallskip\noindent\textbf{Reproduction.}
The scripts are embedded in the PDF and supplied with the source in the archive. The script \texttt{adiabatic.py} tests the energy identity of Theorem~\ref{oscillation} on a finite-dimensional model. The script \texttt{check.py} verifies algebraic identities with SymPy, \texttt{susceptibility.py} solves the radial equation, \texttt{higher.py} computes the higher-degree table, and \texttt{simulate.py} runs the particle tests. The extended study uses \texttt{extended.py}, \texttt{radial.cpp}, \texttt{windows.py} and \texttt{early.py}. The script \texttt{modes.py} computes the spectral scan and step response. The script \texttt{comparison.py} matches the particle sampling times. The archive includes the paired series and both linear sampling grids. The numerical checks do not establish the analytical theorems.

\medskip\noindent{\footnotesize\textbf{Use of AI tools.} This paper was prepared with AI assistance as part of a research programme using tools from Orchestration AI, Anthropic, OpenAI and Orly AI. These tools assisted with the development and checking of mathematical arguments, literature search, computational work and drafting text. The author directed the research, provided oversight of the work, made the decisions on its scope and presentation, reviewed the content and takes full responsibility for it.\par}

\end{document}